\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Multi-point spin correlations of the critical four-state random-cluster model on bi-periodic isoradial graphs},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, four-state Potts model, fuzzy Potts model, isoradial graphs, universality, spin correlations, conformal loop ensemble}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Ext}{\operatorname{ext}}
\newcommand{\dCN}{d_{\mathrm{CN}}}
\newcommand{\du}{d^{\mathrm u}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cC}{\mathcal C}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\fP}{\mathfrak P}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fM}{\mathfrak M}
\newcommand{\fT}{\mathfrak T}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\CR}{\operatorname{CR}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lra}{\leftrightarrow}

\newcommand{\Sq}{\mathsf S}
\newcommand{\Cross}{\mathrm{Cross}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Multi-point spin correlations of the critical four-state\\random-cluster model on bi-periodic isoradial graphs}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{Version 2, December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(G\) be a bi-periodic isoradial graph and consider the critical random-cluster model with cluster weight \(q=4\) and isoradial edge weights on the rescaled graph \(\delta G\). Assign independent fair signs to its open clusters; on the square lattice this is the two-state fuzzy four-state Potts model studied by Chen and Xia. Normalize the spin at each point by the square root of the probability that the point is connected to its translate by a period vector of length close to one. We prove that for every even \(n\) the normalized \(n\)-point spin correlations converge as \(\delta\to0\), and that the limit is the same on every bi-periodic isoradial graph and for every choice of the period vectors: it is a finite combination, through M\"obius inversion over partitions, of functionals of the full-plane nested CLE\(_4\). The normalized probability of every connection pattern of \(n\) points without isolated points converges to a universal limit as well. The limit of the \(n\)-point correlation is the neutral Coulomb-gas sum \(2^{-n/2}\sum_\xi\prod_{i<j}|x_i-x_j|^{\xi_i\xi_j/4}\). We give two derivations of this value: from the theorem of Chen and Xia on the square lattice, and, new in this version, directly from the nested CLE\(_4\). For the second we couple CLE\(_4\) with the Gaussian free field, sum over charges, decompose at a separation scale, and use a one-point estimate of Aru and Lupu; we show that the M\"obius combination of the CLE\(_4\) functionals at radius \(\rho\) is asymptotic to \(2^{-n}C^n\rho^{n/8}\) times the Coulomb-gas sum, where \(C\) is the constant of that estimate. The results are conditional on two preprint statements of Hansen and Manolescu, a coupling of the model on \(G\) with the model on the square lattice and the convergence of the square-lattice loops to CLE\(_4\), and the explicit value also on either the theorem of Chen and Xia or the one-point estimate of Aru and Lupu; we use each as stated. The proof extends our two-point result on isoradial graphs. Multi-point connection events factorize through one local one-arm factor per point, by a square-lattice argument that we carry to \(G\); the local factors cancel between points of the same translation orbit; and the remaining multi-disc connection probabilities converge to nested CLE\(_4\) functionals, the primal or dual type of the macroscopic loops of all blocks being fixed by one global choice.
\end{abstract}

\section{Introduction}\label{sec:intro}

Chen and Xia \cite{cx} study the two-state fuzzy four-state Potts model on the square lattice \(\delta\Z^2\): independent fair signs are assigned to the open clusters of the critical random-cluster model with cluster weight \(q=4\). They prove that its even spin correlations, divided by a power of the two-point function at unit distance, converge to explicit neutral Coulomb-gas sums \cite[Theorem~2.2]{cx}. In \cite{iso} we proved, conditionally on preprint statements, that on every bi-periodic isoradial graph the two-point function of the same model converges to \(|x-y|^{-1/4}\) after a normalization that cancels between points of the same translation orbit \cite[Theorem~1.1]{iso}. Here we treat all \(n\)-point functions. On every bi-periodic isoradial graph the normalized \(n\)-point functions converge, and the limit does not depend on the graph (Theorem~\ref{thm:main}(a)). It is a finite combination of functionals of the full-plane nested CLE\(_4\), and it equals the Coulomb-gas sum (Theorem~\ref{thm:main}(b)). We derive this value in two ways: from \cite[Theorem~2.2]{cx} (Section~\ref{sec:Z}), and, in this version, from the nested CLE\(_4\) itself, through the asymptotic of Theorem~\ref{thm:cle} (Section~\ref{sec:cle}), which replaces \cite[Theorem~2.2]{cx} by the one-point CLE\(_4\) estimate of Aru and Lupu \cite[Proposition~4.2]{al}.

\subsection{Setting}\label{sec:setting}

An embedded planar graph is \emph{isoradial} if every face is inscribed in a circle of radius one whose centre lies in the face \cite[Section~1.2]{hm}. It is \emph{bi-periodic} if it is invariant under translation by two linearly independent vectors; \(T\) denotes its group of translations, a lattice in \(\R^2\). Examples are the square, triangular and hexagonal lattices, each scaled so that its faces have circumradius one \cite[Section~2.1]{hm}. Each edge \(e\) subtends an angle \(\theta_e\in(0,\pi)\) at the centres of its two adjacent faces, and the critical random-cluster model with cluster weight \(q=4\) and isoradial weights gives it the parameter \(p_e=(2\pi-2\theta_e)/(2\pi-\theta_e)\) \cite[Section~2.4]{hm}, \cite[(1.1)]{iso}. For \(1\le q\le4\) the model has a unique infinite-volume measure, and this measure has no infinite cluster \cite[Theorem~1.1]{dlm}. For \(\delta>0\) we write \(\phi^\delta\) for it on the rescaled graph \(\delta G\), and \(v\lra w\) for the event that the vertices \(v\) and \(w\) lie in one open cluster.

\emph{Fuzzy spins.} Given \(\omega\sim\phi^\delta\), sample independent fair signs \(\sigma_C\in\{-1,+1\}\) indexed by the open clusters \(C\) of \(\omega\), and put \(S(v):=\sigma_C\) for \(v\in C\). This is \cite[(2.1)]{cx} on \(\delta G\). We write \(\E\) for the expectation under the joint law. Since \(\E[S(v)S(w)\mid\omega]=\one\{v\lra w\}\), the two-point function is the connection probability.

\emph{Normalization.} Fix \(e\in\R^2\) with \(|e|=1\) and \(t_\delta\in T\) with \(\delta t_\delta\to e\) as \(\delta\to0\), and put
\begin{equation}\label{eq:a}
 a_\delta(v):=\phi^\delta[v\lra v+\delta t_\delta]^{1/2}
\end{equation}
for vertices \(v\) of \(\delta G\). It is positive, since a fixed finite path is open with positive probability. This is the normalization of \cite[Theorem~1.1]{iso}, there with \(e=e_1:=(1,0)\); on the square lattice it is the two-point function at unit distance used by Chen and Xia \cite[(2.2)]{cx} (Section~\ref{sec:Z}).

\subsection{Partitions and the limit function}\label{sec:limitfn}

Let \([n]:=\{1,\dots,n\}\) and let \(\fP_n\) be the set of partitions of \([n]\), ordered by refinement: \(Q\ge\Pi\) if every block of \(\Pi\) lies in a block of \(Q\). Let \(\fP_n^*\subset\fP_n\) consist of the partitions without singletons; if \(\Pi\in\fP_n^*\) and \(Q\ge\Pi\), then \(Q\in\fP_n^*\). A partition is \emph{even} if all its blocks have even size; even partitions lie in \(\fP_n^*\). Let \(\mu\) be the M\"obius function of \((\fP_n,\le)\) \cite{rota}, that is, the inverse of \(\zeta(\Pi,Q):=\one\{\Pi\le Q\}\) \cite[Lemma~3.3]{mp}. For vertices \(v=(v_1,\dots,v_n)\) of \(\delta G\), \(Q\in\fP^*_n\) and \(\Pi\in\fP_n\) let
\begin{align*}
 \cC(Q;v)&:=\bigcap_{a\in Q}\{\text{all }v_i,\ i\in a,\text{ lie in one open cluster}\},\\
 \cG(\Pi;v)&:=\{\text{the partition of }[n]\text{ induced by the open clusters of }v_1,\dots,v_n\text{ equals }\Pi\},
\end{align*}
as in \cite[Sections~1.1 and~3]{mp} on \(\delta\Z^2\).

\emph{The CLE functional.} Let \(\Gamma\) be the full-plane nested CLE\(_4\) \cite[Section~5]{iso}. Almost surely its loops are disjoint Jordan curves, and the parent--child graph of the loops is a tree with exactly two proper two-colourings \cite[Lemma~5.4]{iso}; we call the two colour classes of this bipartition the \emph{colour classes}. For a loop \(L\) with children \(L'\) and an open set \(B\subset\R^2\), \emph{\(K(L)\) meets \(B\)} means that \(B\not\subset\Ext L\) and \(B\not\subset\Int L'\) for every child \(L'\) of \(L\) \cite[(2.2)]{iso}. For \(a\subset[n]\) with \(|a|\ge2\), centres \(c=(c_1,\dots,c_n)\) and \(r>0\), a loop \(L\) is \emph{good for \((a;c,r)\)} if \(K(L)\) meets \(B_r(c_j)\) for every \(j\in a\), where \(B_r(c)\) is the open disc. For distinct \(x_1,\dots,x_n\) let \(d:=\min_{i\ne j}|x_i-x_j|\), and for \(Q\in\fP^*_n\) and \(0<\rho<d/2\) put
\begin{equation}\label{eq:NQ}
 N_\rho(Q;x):=\sum_{\fc}\ \prod_{a\in Q}\one\{\text{some }L\in\fc\text{ is good for }(a;x,\rho)\},\qquad Y_Q(\rho;x):=\tfrac12\,\E[N_\rho(Q;x)],
\end{equation}
the sum running over the two colour classes. For \(n=2\) and \(Q=\{[2]\}\), \(N_\rho(Q;x)\) is the number \(N_\rho(x_1,x_2)\) of colour classes containing a loop good for both discs, and \(Y_Q(\rho;x)=Y(x_1,x_2;\rho)\) is the two-ball functional of \cite[(2.3)]{iso}. For \(0<\rho<1/2\), \(Y(0,e_1;\rho)>0\) \cite[Proposition~6.3]{iso}. For \(Q\in\fP^*_n\) and even \(n\) put
\begin{equation}\label{eq:PC}
 P_C(Q;x):=\lim_{\rho\to0}\frac{Y_Q(\rho;x)}{Y(0,e_1;\rho)^{n/2}},\qquad F_n(x):=\sum_{\Pi\text{ even}}\ \sum_{Q\ge\Pi}\mu(\Pi,Q)\,P_C(Q;x),
\end{equation}
the first sum running over the even partitions of \([n]\); the limit \(P_C(Q;x)\) is defined in the same way for odd \(n\). Its existence is part of Theorem~\ref{thm:patterns}.

\subsection{Results}\label{sec:results}

The hypotheses (H1), (H2), (CX) and (AL) are stated in Section~\ref{sec:hyp}. The hypotheses used by each statement are listed in brackets; two brackets joined by ``or'' give two proofs.

\begin{theorem}\label{thm:main}
Let \(q=4\), let \(G\) be a bi-periodic isoradial graph with translation group \(T\), let \(e\in\R^2\) with \(|e|=1\), let \(t_\delta\in T\) satisfy \(\delta t_\delta\to e\) as \(\delta\to0\), and let \(a_\delta\) be given by \eqref{eq:a}. Let \(n\ge2\) be even, let \(x_1,\dots,x_n\in\R^2\) be distinct, and let \(v^\delta_i\) be vertices of \(\delta G\) with \(v^\delta_i\to x_i\) as \(\delta\to0\), for every \(i\in[n]\).
\begin{enumerate}
\item[(a)] \textup{[H1, H2]} The limit
\[
 L_G(x):=\lim_{\delta\to0}\frac{\E\bigl[S(v^\delta_1)\cdots S(v^\delta_n)\bigr]}{a_\delta(v^\delta_1)\cdots a_\delta(v^\delta_n)}
\]
exists and equals \(F_n(x)\). In particular it depends neither on \(G\), nor on \(e\) and \((t_\delta)\), nor on \((v^\delta)\), and it is invariant under translations and rotations applied to all \(x_i\) at once.
\item[(b)] \textup{[H1, H2, CX Thm~2.2] or [H1, H2, AL Prop~4.2]} For every even \(n\ge2\) and all distinct \(x_1,\dots,x_n\in\R^2\),
\[
 F_n(x)=2^{-n/2}\sum_{\substack{\xi\in\{-1,+1\}^n\\ \xi_1+\dots+\xi_n=0}}\ \prod_{1\le i<j\le n}|x_i-x_j|^{\xi_i\xi_j/4}.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:patterns}
\textup{[H1, H2]} Let \(q\), \(G\), \(T\), \(e\), \((t_\delta)\) and \(a_\delta\) be as in Theorem~\ref{thm:main}. Let \(n\ge2\), of either parity, let \(x_1,\dots,x_n\in\R^2\) be distinct, and let \(v^\delta_i\to x_i\) be vertices of \(\delta G\).
\begin{enumerate}
\item[(i)] For every \(Q\in\fP^*_n\) the limit \(P_C(Q;x)\) in \eqref{eq:PC} exists and lies in \((0,\infty)\), it is invariant under translations and rotations applied to all \(x_i\) at once, and
\[
 \lim_{\delta\to0}\frac{\phi^\delta[\cC(Q;v^\delta)]}{a_\delta(v^\delta_1)\cdots a_\delta(v^\delta_n)}=P_C(Q;x).
\]
\item[(ii)] For every \(\Pi\in\fP^*_n\),
\[
 \lim_{\delta\to0}\frac{\phi^\delta[\cG(\Pi;v^\delta)]}{a_\delta(v^\delta_1)\cdots a_\delta(v^\delta_n)}=\sum_{Q\ge\Pi}\mu(\Pi,Q)\,P_C(Q;x).
\]
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:cle}
\textup{[H2, AL Prop~4.2]} Let \(C_*\in(0,\infty)\) be the constant \(C^{\rm loop}_{{\rm SLE}_4}\) of \textup{(AL)}. For every even \(n\ge2\) and all distinct \(x_1,\dots,x_n\in\R^2\), as \(\rho\to0\),
\[
 \sum_{\Pi\text{ even}}\ \sum_{Q\ge\Pi}\mu(\Pi,Q)\,Y_Q(\rho;x)=2^{-n}C_*^n\,\rho^{n/8}\,\Sigma_n(x)\,\bigl(1+o(1)\bigr),
\]
where
\[
 \Sigma_n(x):=\sum_{\substack{\xi\in\{-1,+1\}^n\\ \xi_1+\dots+\xi_n=0}}\ \prod_{1\le i<j\le n}|x_i-x_j|^{\xi_i\xi_j/4}.
\]
In particular \(Y(0,e_1;\rho)=\frac12C_*^2\rho^{1/4}(1+o(1))\).
\end{theorem}

The left side is defined from \(\Gamma\) alone, and Theorem~\ref{thm:cle} does not use (H1) or (CX). Together with Theorem~\ref{thm:patterns}(i) it gives \(F_n(x)=2^{-n/2}\Sigma_n(x)\), the identity of Theorem~\ref{thm:main}(b).

\begin{remark}[Two points]\label{rem:n2}
For \(n=2\), Theorem~\ref{thm:main} gives the limit \(F_2(x)=\frac12\cdot2|x_1-x_2|^{-1/4}=|x_1-x_2|^{-1/4}\), which is \cite[Theorem~1.1]{iso} (with \cite[Remark~1.3]{iso} for reference vectors \(e\ne e_1\)). There the value came from the square-lattice two-ball estimates \cite[Corollary~4.2 and Proposition~4.1]{cdh}, through the hypothesis (Z1) of \cite{iso}; here it comes from \cite[Theorem~2.2]{cx}, or from Theorem~\ref{thm:cle} with \(n=2\). The value of the two-point ratio needs neither: in version~2 of \cite{iso}, in preparation, \(Y(0,x;\rho)/Y(0,e_1;\rho)\to|x|^{-1/4}\) is proved under (H2) alone, from the lattice factorization, the exact scale invariance of \(\Gamma\) and the one-arm exponent \(1/8\) of nested CLE\(_4\) (Lemma~\ref{lem:onearm} and a matching lower bound); so \cite[Theorem~1.1]{iso} holds under (H1) and (H2) without (Z1).
\end{remark}

\begin{remark}[Which hypotheses are needed for what]\label{rem:hyp-use}
The function \(F_n\) is defined from \(\Gamma\) alone. For \(G=\Sq\), the isoradial square lattice of Section~\ref{sec:conventions}, the proofs below do not use (H1): Corollary~\ref{cor:YG} reduces to Proposition~\ref{prop:SQ}, and \cite[Corollary~6.5]{iso} to \cite[Proposition~6.3]{iso}. Hence the existence of the limits \(P_C(Q;x)\), and the identity of Theorem~\ref{thm:main}(b) as a statement about \(F_n\), need only (H2), respectively (H2) and (CX), or (H2) and (AL); Theorem~\ref{thm:cle} needs (H2) and (AL). (H1) is needed to pass from \(\Sq\) to other graphs \(G\), that is, for the universality in Theorem~\ref{thm:main}(a) and for the value of \(L_G\) on \(G\ne\Sq\).
\end{remark}

\begin{remark}[The normalization]\label{rem:norm}
As in \cite{iso}, no claim is made about the behaviour of \(a_\delta(v)\) in \(\delta\), which at \(q=4\) is expected to involve a logarithmic correction \cite[p.~3]{cx}, nor about the ratio of the local factors of different translation orbits. The proof writes each connection probability as a product of one local factor per point and a macroscopic quantity; the local factor of \(v\) depends on \(v\) only through its \(T\)-orbit, so dividing by \(a_\delta(v)\) removes it, whatever orbits the points belong to.
\end{remark}

\begin{remark}[Bi-periodicity]\label{rem:periods}
Hansen and Manolescu define bi-periodicity with periods in \(\Z^2\) \cite[p.~2]{hm}. As in \cite[Remark~1.4]{iso}, we read the definition with periods in \(\R^2\), since their proof of \cite[Corollary~1.2]{hm} applies \cite[Theorem~1.1]{hm} to rotated graphs. A reader who prefers the literal reading may restrict Theorems~\ref{thm:main} and~\ref{thm:patterns} to graphs with periods in \(\Z^2\). Theorem~\ref{thm:main}(b) is not affected: its proof uses only the lattice \(\Sq\), which has periods in \(\Z^2\).
\end{remark}

\subsection{Hypotheses}\label{sec:hyp}

We use the following preprint statements as stated, at the versions cited, and we did not reprove them. Write \(\Sq\) for the square lattice \(\sqrt2\,\Z^2\) rotated by \(\pi/4\), the isoradial square lattice of \cite[Section~2.1]{hm}, and \(\phi^\delta_{\Sq}\) for its critical measure, whose edge parameter is \(2/3\). Loops, their orientation and the Camia--Newman distance \(\dCN\) are as in \cite[Sections~2.3 and~2.4]{iso}. (H1) and (H2) are the hypotheses of the same names in \cite[Section~1.2]{iso}, quoted there in the same way.

\begin{description}
\item[(H1)] Hansen--Manolescu \cite[Theorem~1.1]{hm}: \emph{``Fix \(q\in[1,4]\). For any bi-periodic isoradial graph \(G\), there exists \(c>0\) such that, for all \(\delta\le1\), \(\dCN(\phi^\delta_G,\phi^\delta_{\sqrt2\Z^2})\le\delta^c\).''} Here the loops are oriented so that the dual open edges lie on their left, the distance between two loops is an infimum over orientation-preserving reparametrizations, and \(\dCN\) between configurations is two-sided \cite[pp.~2--3]{hm}. We use it at \(q=4\).
\item[(H2)] Hansen--Manolescu \cite[Corollary~1.3]{hm} for \(G=\Sq\): \emph{``Fix \(q=4\) and \(G\) a bi-periodic isoradial graph. Then \(\phi^\delta_G\) converges, as \(\delta\searrow0\), to the full-plane nested CLE\(_4\)''}, and \emph{``the convergence above holds for the \(\dCN\) distance''} \cite[p.~4]{hm}. We use it only for the square lattice and only after forgetting orientations. For the square lattice this is the theorem of Averous, Duminil-Copin, He, Lammers and Manolescu \cite[Theorem~1.2]{adhlm}, convergence to CLE\(_4\) in simply connected domains, carried to the full plane by the local-limit remark of \cite[p.~4]{hm}.
\item[(CX)] Chen--Xia \cite[Theorem~2.2, p.~3]{cx}: \emph{``For every \(n\in2\N\) and distinct points \((x_1,\cdots,x_n)\in(\R^2)^n\), we have}
\[
 \lim_{\delta\to0}\varrho(\delta)^{-\frac n2}\,\E_\delta\bigl[S_{(x_1)_\delta}\cdots S_{(x_n)_\delta}\bigr]=\sum_{\substack{\xi\in\{-1,+1\}^n\\ \sum_{i=1}^n\xi_i=0}}\ \prod_{1\leqslant i<j\leqslant n}|x_i-x_j|^{\frac{\xi_i\xi_j}4}.\textrm{''}
\]
This is \cite[(2.3)]{cx}. Here \(S\) is the fuzzy spin field \cite[(2.1), p.~3]{cx} built on the critical random-cluster measure \(\phi_{\delta\Z^2}\) with \(q=4\) and \(p=p_c=2/3\) \cite[pp.~2--3]{cx}, \(\E_\delta\) its expectation, \(z_\delta\) is \emph{``the closest point on \(\delta\Z^2\) (if there is more than one nearest point, we choose one according to a fixed order)''} \cite[p.~3]{cx}, and
\[
 \varrho(\delta):=\tfrac12\,\E_\delta\bigl[S_{(0,0)_\delta}S_{(1,0)_\delta}\bigr]
\]
\cite[(2.2), p.~3]{cx}. In the printed (2.2) the factor \(\frac12\) is a stacked fraction; the proof of \cite[Theorem~2.2]{cx} on p.~5, \emph{``\(\lim_{\delta\to0}f(\delta)^{-2}(2\varrho(\delta))=2^{-1}e^{2c_0}\)''}, and the remark on p.~4 that for \(n=2\) the right side of (2.3) equals \(2|x_1-x_2|^{-1/4}\) confirm this reading. The proof of \cite[Theorem~2.2]{cx} uses the estimate \cite[(3.11)]{cx}, which is stated there with a reference to a mixing property; it is proved at \(q=4\) in \cite[Theorem~A and Corollary~B]{mp} with one local factor per disc, and in the form with a common factor in \cite[Proposition~C]{mp}, conditionally on two other steps of the proof in \cite{cx}. We use \cite[Theorem~2.2]{cx} only as stated.
\item[(AL)] Aru--Lupu \cite[Proposition~4.2, p.~46]{al}: \emph{``As \(r\to0\), \(\PP(E_D(r))=C^{\rm loop}_{{\rm SLE}_4}\,r^{1/8}(1+o(1))\), where \(C^{\rm loop}_{{\rm SLE}_4}\) is an expectation under \(\mu^{\rm loop}_{{\rm SLE}_4}\) of an explicit functional, determined in Proposition~4.5.''} Here \(D\) is the unit disc, \(\mathcal L_D\) is the Brownian loop soup in \(D\) at the critical intensity, and, for \(r\in(0,1)\), \emph{``\(E_D(r)=\{\)No cluster of \(\mathcal L_D\) surrounds \(D(0,r)\}\)''} \cite[p.~46]{al}. By the first lines of the proof \cite[p.~47]{al}, \emph{``By [SW12], the outer boundary \(C_0\) is the same as the CLE\(_4\) loop surrounding 0. Then the event \(E_D(r)\) is the same as \(E_D(r)=\{d(0,\partial_eC_0)<r\}\).''} So, with \(\gamma_1\) the loop surrounding \(0\) of a CLE\(_4\) in \(\mathbb D\) and \(C_*:=C^{\rm loop}_{{\rm SLE}_4}\), \(\PP[\dist(0,\gamma_1)<r]=C_*r^{1/8}(1+o(1))\). We show \(0<C_*<\infty\) in Lemma~\ref{lem:Cstar}; it can also be read off the formula of \cite[Proposition~4.5]{al}. We use \cite[Proposition~4.2]{al} only as stated.
\end{description}

(CX) and (AL) are alternatives: the identification of Section~\ref{sec:Z} uses (CX) and not (AL), and that of Section~\ref{sec:cle} uses (AL) and not (CX). We use neither the oriented content of \cite[Corollary~1.3]{hm} nor the hypothesis (Z1) of \cite{iso}. All other inputs are published and refereed \cite{dlm,dm,mww,sw,kw,rota,ssw,ss13,as18} or are proved in our earlier papers \cite{iso,mp}, which we cite with exact locators. In Section~\ref{sec:cle} we quote the Gaussian free field statements in the formulation of Alcalde L\'opez and Sep\'ulveda \cite[Section~2]{als}, a preprint; their sources are \cite{ss13} and \cite[Section~3]{as18}.

\emph{Where the hypotheses enter.} (H2) enters through the coupling of \cite[Setup~5.1]{iso} between the square-lattice loops and \(\Gamma\). Local finiteness of \(\Gamma\) \cite[Proposition~5.2]{iso} is proved through this coupling, and the null-event and loop-tree lemmas \cite[Lemmas~5.3 and~5.4]{iso} rest on it; so (H2) is used in the definition of the colour classes in \eqref{eq:NQ}, in Lemma~\ref{lem:transfer}, Proposition~\ref{prop:SQ} and Proposition~\ref{prop:CQ}, and, through \cite[Corollary~6.5]{iso}, in Proposition~\ref{prop:PC}. (H1) enters through the coupling claim in the proof of \cite[Proposition~6.4]{iso}, in Proposition~\ref{prop:CQ}, and through \cite[Corollary~6.5]{iso}, which combines \cite[Propositions~6.3 and~6.4]{iso}, in Proposition~\ref{prop:PC}; it holds trivially for \(G=\Sq\). (CX) enters only in Section~\ref{sec:Z}. In Section~\ref{sec:cle}, (H2) enters through the colour classes, through Theorem~\ref{thm:patterns}(i) for \(G=\Sq\), and through the coupling of \cite[Setup~5.1]{iso} in Lemmas~\ref{lem:arms} and~\ref{lem:remainder}; (AL) enters only in Lemma~\ref{lem:local}(b), where the probability that the local loop around a point avoids its disc must be asymptotic to a constant times \((\rho/\CR)^{1/8}\) uniformly over the conformal radii \(\CR\in[k_0\rho,r_*]\): two-sided bounds of order \((\rho/\CR)^{1/8}\) would not suffice. Bi-periodicity of \(G\) enters through (H1), through the lattice estimates of \cite[Section~3]{iso} behind Lemma~\ref{lem:factor} (the box-crossing estimates are moved by translations in \(T\) \cite[Proposition~3.1]{iso}), and in Proposition~\ref{prop:PC}, where the local factors are constant on \(T\)-orbits. Lemmas~\ref{lem:dual}--\ref{lem:parity} are unconditional.

\subsection{Strategy}\label{sec:strategy}

\emph{Step 1: parity and M\"obius inversion} (Section~\ref{sec:parity}). As observed in \cite[p.~3]{cx}, the spin correlation is the probability that the open clusters of the points induce an even partition. Each exact pattern \(\cG(\Pi;v)\) is a signed combination of the increasing events \(\cC(Q;v)\), \(Q\ge\Pi\) \cite[Lemma~3.3]{mp}. So it suffices to find the limit of each normalized \(\phi^\delta[\cC(Q;v)]\).

\emph{Step 2: factorization} (Section~\ref{sec:factor}). For a small radius \(\rho\),
\[
 \phi^\delta[\cC(Q;v)]=\bigl(1+O((\rho/d_0)^c)\bigr)\prod_{k=1}^n\theta_\delta(v_k,\rho)\ \phi^\delta[\cY(Q;D)],
\]
where \(\cY(Q;D)\) asks, for each block, for one open cluster meeting the discs \(D(v_i,\rho)\) of the block, and \(\theta_\delta(v,\rho)\) is the local one-arm factor of \cite[(3.2)]{iso}. On \(\delta\Z^2\) this is \cite[Lemma~3.1]{mp}, and for one block of two points on \(G\) it is \cite[Proposition~3.6]{iso}. We carry the multi-block argument to \(G\): planar duality on \(G\), the arm bound of \cite[Corollary~3.2(c)]{iso}, and a weighted form of the one-arm ratio mixing of \cite[Proposition~3.5(iii)]{iso} replace their square-lattice counterparts, and no translation invariance is used.

\emph{Step 3: cancellation} (Section~\ref{sec:proofs}). By \cite[Proposition~3.6]{iso}, \(a_\delta(v_k)^2\) is \(\theta_\delta(v_k,\rho)^2\) times a two-disc probability, up to \(1+O((\rho/d_0)^c)\), since \(\theta_\delta\) is constant on \(T\)-orbits. So the local factors cancel exactly in the ratio of Theorem~\ref{thm:patterns}(i).

\emph{Step 4: multi-disc limits} (Section~\ref{sec:limits}). We show \(\phi^\delta[\cY(Q;D)]\to Y_Q(\rho;x)\), following \cite[Section~6]{iso}. On \(\Sq\), the macroscopic bijection of loops \cite[Proposition~6.1]{iso} matches the loops that are good for the blocks; the primal or dual type of a discrete loop must then match the colour class of its partner simultaneously for all blocks. We take the finite set of continuum loops that are good for some block, connect any two of them through a common ancestor, choose one window containing all these ancestors, and conclude that one global bijection between colour classes and types serves all of them. On \(G\) the type of each loop is read off its orientation through the oriented coupling (H1), loop by loop, as in \cite[Proposition~6.4]{iso}.

\emph{Step 5: identification through (CX)} (Section~\ref{sec:Z}). Since \(\delta\Z^2\) is a rotation of \((\delta/\sqrt2)\Sq\), Theorem~\ref{thm:main}(a) on \(\Sq\) with a diagonal reference vector is a statement on \(\delta\Z^2\) normalized by \(2\varrho(\delta)\), and (CX) evaluates it.

\emph{Step 6: identification from CLE\(_4\)} (Section~\ref{sec:cle}). In the coupling of CLE\(_4\) with the Gaussian free field as the boundaries of a two-valued local set at heights \(\pm\pi\), with independent symmetric labels, the characteristic function of the circle averages of the field around \(x_1,\dots,x_n\) with charges \(\xi_j\in\{\pm1\}\) becomes the mean of a product over the nested loops of \(\cos(\frac\pi2\sum_j\xi_j\nu_j(\Int L))\) (Lemma~\ref{lem:gff}). Summing over the charges with \(\sum_j\xi_j\in4\Z\) turns this product into the indicator that the points sit in blocks of even size at nesting depths of one parity (Lemma~\ref{lem:charge}). We decompose the nested CLE\(_4\) at a separation scale \(r_*\) (Lemma~\ref{lem:decomp}): the loops near each point contribute a local factor whose conditional mean is \((\rho/\CR)^{1/8}\) in the field identity and \(C_*(\rho/\CR)^{1/8}(1+o(1))\) for the event that the local loops do not separate the point from its disc (Lemma~\ref{lem:local}, by (AL)). By M\"obius inversion over the colour classes the latter event gives the combination of the \(Y_Q\) (Lemma~\ref{lem:link}), and in the full plane the field side equals \(\rho^{n/8}\Sigma_n(x)\) (Corollary~\ref{cor:discs}, Lemma~\ref{lem:plane}). The remaining configurations are controlled by lattice arm bounds and the one-arm exponent of nested CLE\(_4\) (Lemmas~\ref{lem:onearm}, \ref{lem:arms} and~\ref{lem:remainder}).

\subsection{Credits}\label{sec:credits}

Each technique used here is due to others, and we credit it where it is used. The fuzzy Potts model at \(q=4\), the normalization by the two-point function at unit distance, the even-partition expansion of the spin correlations and the Coulomb-gas value are due to Chen and Xia \cite{cx}. M\"obius functions of partially ordered sets are due to Rota \cite{rota}; their use for exact connection patterns, and the factorization of multi-block connection events through local factors, follow our earlier papers \cite[Section~3]{p1} (on \(\Z^2\) for \(1\le q<4\)) and \cite[Section~3]{mp} (on \(\Z^2\) at \(q=4\)). The lattice estimates on \(G\) are those of \cite[Section~3]{iso}, which rest on the box-crossing estimates of Duminil-Copin, Li and Manolescu \cite{dlm} and the mixing estimate of Duminil-Copin and Manolescu \cite[Proposition~2.9]{dm}; the one-arm ratio mixing is an annular coupling in the tradition of Garban, Pete and Schramm \cite{gps}, and its infinite-volume limit is an incipient infinite cluster in the sense of Kesten \cite{kesten}. The coupling of an isoradial graph with the square lattice and the convergence to CLE\(_4\) are due to Hansen and Manolescu \cite{hm}, building on Averous, Duminil-Copin, He, Lammers and Manolescu \cite{adhlm}. The CLE facts we use, through \cite[Section~5]{iso}, are due to Sheffield and Werner \cite{sw}, Kemppainen and Werner \cite{kw}, and Miller, Watson and Wilson \cite{mww}. The functional \eqref{eq:NQ} is the multi-block version of the two-ball functional of \cite[(2.3)]{iso}, which is the CLE\(_4\) case of that of \cite[Section~3]{p1}. In Section~\ref{sec:cle}, the coupling of CLE\(_4\) with the Gaussian free field is due to Miller and Sheffield and is written in \cite[Section~3]{as18}, local sets are due to Schramm and Sheffield \cite{ss13}, and we quote both in the formulation of Alcalde L\'opez and Sep\'ulveda \cite{als}. The law of the conformal radii of nested CLE\(_4\) loops is due to Schramm, Sheffield and Wilson \cite{ssw}, the restriction property and the equivalence of constructions to Sheffield and Werner \cite{sw}, the coupling of nested CLEs in different domains and the full-plane limit to Kemppainen and Werner \cite{kw}, and the nesting estimates to Miller, Watson and Wilson \cite{mww}. The decomposition at a separation scale, with local domains around the points and a local factor \(\CR^{-1/8}\) times the constant of the one-point estimate, is the structure of \cite[Proposition~4.3]{al}, and \cite[Theorem~1.1]{al} treats two points in one nested gasket of a bounded domain and identifies the result with a vertex correlator of the field. The charge completion (Lemma~\ref{lem:charge}) and its combination with the M\"obius inversion over the colour classes are what Section~\ref{sec:cle} adds.

\subsection{Organization}

Section~\ref{sec:prelim} fixes notation and lists the statements of \cite{iso} that we use. Section~\ref{sec:factor} proves the factorization on \(G\), and Section~\ref{sec:parity} the parity and inversion identities. Section~\ref{sec:limits} proves the multi-disc limits, Section~\ref{sec:proofs} proves Theorems~\ref{thm:patterns} and~\ref{thm:main}(a), Section~\ref{sec:Z} proves Theorem~\ref{thm:main}(b) under (CX), Section~\ref{sec:cle} proves Theorem~\ref{thm:cle} and Theorem~\ref{thm:main}(b) under (AL), and Section~\ref{sec:scope} discusses the scope.

\subsection*{Changes in version 2}

Version~1 of this paper is \cite{v1}. This version adds Theorem~\ref{thm:cle} and Section~\ref{sec:cle}, a derivation of the value in Theorem~\ref{thm:main}(b) directly from the nested CLE\(_4\), conditional on (H2) and the one-point estimate (AL) of Aru and Lupu in place of the theorem (CX) of Chen and Xia; Theorem~\ref{thm:main}(b) now holds under [H1, H2, CX Thm~2.2] or [H1, H2, AL Prop~4.2]. The abstract, the introduction, Remarks~\ref{rem:n2} and~\ref{rem:hyp-use}, the list of hypotheses with the map of where they enter, the strategy, the credits and the bibliography are updated accordingly. Sections~\ref{sec:prelim}--\ref{sec:Z} are unchanged, apart from the title of Section~\ref{sec:Z}.

\section{Notation and inputs}\label{sec:prelim}

\subsection{Conventions}\label{sec:conventions}

We use the notation of \cite[Section~2]{iso}. \(G=(V,E)\) is a bi-periodic isoradial graph with translation group \(T\), normalized so that every face is inscribed in a circle of radius one; edges of \(G\) and of its dual \(G^*\) have length less than \(2\). For \(x\in\R^2\) and \(r>0\), \(\Lambda_r(x)\) denotes both the set of vertices of \(G\) in the square \(x+[-r,r]^2\) and the subgraph they induce, and \(\Lambda^*_r(x)\) the set of dual vertices in the same square. \(E(H)\) is the edge set of a subgraph \(H\) and \(\partial H\) the set of its vertices with a \(G\)-neighbour outside \(V(H)\); by \cite[(2.1)]{iso}, \(\partial H\cap\Lambda_{r-2}(x)=\varnothing\) whenever \(V(H)\supset\Lambda_r(x)\). \(B_r(a)\) is the open Euclidean disc, and \(D(a,r)\) the set of vertices of \(\delta G\) in it. \(\phi_G\) is the infinite-volume measure on \(G\) and \(\phi^\delta=\phi_{\delta G}\). The lattice \(\Sq\) is the set of \((m,n)\in\Z^2\) with \(m+n\) even, with edges between points at distance \(\sqrt2\); its dual is \(\Sq+h\) with \(h:=(1,0)\), and the dual configuration of \(\omega\sim\phi_{\Sq}\) has the law of \(\phi_{\Sq}\) translated by \(h\) \cite[Section~2.2]{iso}. Constants depend only on \((G,q)\) unless stated otherwise.

For vertices \(v=(v_1,\dots,v_n)\), sets \(D=(D_1,\dots,D_n)\) of vertices and \(Q\in\fP^*_n\) let
\[
 \cY(Q;D):=\bigcap_{a\in Q}\{\text{some open cluster meets }D_i\text{ for every }i\in a\}.
\]
\(\cC(Q;v)\) and \(\cY(Q;D)\) are increasing. For \(H\in\{G,\Sq\}\), centres \(c=(c_1,\dots,c_n)\) and \(r>0\) put
\[
 Y^H_\delta(Q;c,r):=\phi_{\delta H}\bigl[\cY\bigl(Q;(D_H(c_j,r))_{j\in[n]}\bigr)\bigr],
\]
with \(D_H(c,r)\) the set of vertices of \(\delta H\) in \(B_r(c)\). For \(n=2\) and \(Q=\{[2]\}\) this is \(Y^H_\delta(c_1,c_2;r)\) of \cite[Section~2.3]{iso}.

\subsection{Statements of the two-point paper}\label{sec:inputs}

We use the following statements of \cite{iso}, with its numbering. Its Section~3 holds for \(1\le q\le4\) and uses no preprint input.

\begin{itemize}
\item \emph{Arm bound} \cite[Corollary~3.2(c)]{iso}: \emph{``For \(s_0(4)\le r\), \(R\ge4r\) and \(z\in\R^2\), conditionally on every configuration of the edges outside \(E(\Lambda_R(z))\setminus E(\Lambda_r(z))\) (in any finite \(H\supset\Lambda_R(z)\) with any boundary condition), the probability of an open path from \(\Lambda_r(z)\) to \(V\setminus\Lambda_R(z)\) is at most \((1-c_0(4))^{-1}(r/R)^{c_1}\), and the same holds for dual-open paths.''} By the DLR property \cite[Section~2.2]{iso} the same bound holds under \(\phi_G\).
\item \emph{One-arm ratio mixing} \cite[Proposition~3.5]{iso}, with constants \(K\ge8\), \(u_0\ge1\), \(C\), \(c\), and the law \(P^B_{\infty,x}\) of its part (ii). Part (iii) reads: \emph{``Let \(v-2\ge Ku\) and let \(\omega_{\rm out}\) be the configuration of \(E\setminus E(\Lambda_v(x))\). Let \(\cT=\cT(\omega_{\rm out})\) be a measurable union of clusters of the graph \((V,\text{open edges of }\omega_{\rm out})\), contained in \(V\setminus\Lambda_{v-2}(x)\), or a fixed set of vertices outside \(\Lambda_v(x)\). Then \(\phi_G[X\one\{B\lra\cT\}]=(1+\eta)P^B_{\infty,x}[X]\,\phi_G[B\lra\cT]\) with \(|\eta|\le C(u/v)^c\)''}, for \(x\in\R^2\), \(u\ge u_0\), non-empty \(B\subset\Lambda_u(x)\) and \(X\colon\{0,1\}^{E(\Lambda_u(x))}\to[0,\infty)\). Enlarging \(u_0\) does not affect any statement of \cite{iso} that we use, and we assume \(u_0\ge s_0(4)\).
\item \emph{The local factor} \cite[(3.2)]{iso}: for a vertex \(v\) of \(\delta G\), \(\rho>0\) and \(d_0\in(0,1]\), with \(\rho':=\rho^{2/3}d_0^{1/3}\),
\[
 \theta_\delta(v,\rho):=P^{D(v,\rho)}_{\infty,v}\bigl[v\lra\partial\Lambda_{\rho'}(v)\text{ by a path of }E(\Lambda_{\rho'}(v))\bigr],
\]
the law of \cite[Proposition~3.5(ii)]{iso} being taken on \(\delta G\), that is, on \(G\) scaled by \(N:=1/\delta\).
\item \emph{Factorization} \cite[Proposition~3.6]{iso}: \emph{``Let \(d_0\in(0,1]\) and \(\rho>0\) with \((\rho/d_0)^{1/3}\le1/(2K)\) and \(\delta\le\rho/u_0\), and let \(v,w\) be vertices of \(\delta G\) with \(|v-w|\ge4d_0\). Then \(\phi^\delta[v\lra w]=(1+\eps_1)\,\theta_\delta(v,\rho)\,\theta_\delta(w,\rho)\,Y^G_\delta(v,w;\rho)\), \(|\eps_1|\le C(\rho/d_0)^c\). Moreover \(\theta_\delta(v,\rho)>0\), and \(\theta_\delta(v+\delta t,\rho)=\theta_\delta(v,\rho)\) for every \(t\in T\).''}
\item \emph{Loops and clusters} \cite[Lemma~4.1]{iso}: on \(\delta H\), \(H\in\{G,\Sq\}\), for a configuration without infinite primal or dual cluster, each loop \(\ell\) is the outer boundary of exactly one cluster \(C(\ell)\), primal (type~p) or dual (type~d); the children of \(\ell\) have the opposite type; every point of the region of \(C(\ell)\) is within \(3\delta\) of a vertex of \(C(\ell)\) (part (b)); and for \(B=B_r(a)\) with \(r>3\delta\): \emph{``If \(C(\ell)\) has a vertex in \(B\), then \(K(\ell)\) meets \(B\). If \(K(\ell)\) meets \(B^-\), then \(C(\ell)\) has a vertex in \(B\)''}, where \(B^-:=B_{r-3\delta}(a)\) (part (c)). Loops of type~p run clockwise and loops of type~d counterclockwise \cite[Section~2.3]{iso}.
\item \emph{The full-plane CLE\(_4\)} \cite[Section~5]{iso}: the facts (C1)--(C3); the coupling of \cite[Setup~5.1]{iso} of the loop ensembles \(\cL_n\) of \(\phi^{\delta_n}_{\Sq}\) with \(\Gamma\) along a subsequence, with partners and error \(\eps_n\); local finiteness \cite[Proposition~5.2]{iso}; null events \cite[Lemma~5.3]{iso} and admissible radii (defined after it); the loop tree \cite[Lemma~5.4]{iso}; nesting under closeness \cite[Lemma~5.5]{iso}.
\item \emph{Limits} \cite[Section~6]{iso}: the macroscopic bijection \(L\mapsto\ell_n(L)\) on \(\Sq\) \cite[Proposition~6.1]{iso}; the transfer lemma \cite[Lemma~6.2]{iso}; \cite[Proposition~6.3]{iso}, which includes \emph{``The function \(\rho\mapsto Y(x,y;\rho)\) is non-decreasing, continuous and positive on \((0,|x-y|/2)\), and \(Y\) is invariant under translations and rotations of the pair \((x,y)\)''}; the coupling claim in the proof of \cite[Proposition~6.4]{iso}; and \cite[Corollary~6.5]{iso}: \emph{``Under the same assumptions, \(Y^G_\delta(a_\delta,b_\delta;\rho)\to Y(x,y;\rho)\)''}, that is, for \(x\ne y\), \(0<\rho<|x-y|/2\), \(a_\delta\to x\) and \(b_\delta\to y\).
\end{itemize}

\section{Factorization of increasing events on \texorpdfstring{\(G\)}{G}}\label{sec:factor}

In this section \(1\le q\le4\), \(\phi_G\) is the critical isoradial measure on \(G\) with cluster weight \(q\), and \(G\) has mesh one except where \(\delta G\) is named.

\begin{lemma}[Planar duality on \(G\)]\label{lem:dual}
Let \(z\in\R^2\) and \(0<s\) with \(s+16\le s'\), and let \(F\) be a set of edges of \(G\) containing every edge that meets the closed region \(A:=(z+[-s',s']^2)\setminus(z+(-s,s)^2)\). Let \(\omega\) be a configuration and \(\omega_F\) the configuration in which the edges of \(F\) have their \(\omega\)-states and all other edges are closed. Let \(\pi_1,\pi_2\) be two paths of \(\omega\)-open edges of \(F\), each from a vertex in \(z+[-s,s]^2\) to a vertex outside \(z+[-s',s']^2\), that lie in distinct \(\omega_F\)-clusters, at least one of which is finite. Then a path of \(\omega\)-dual-open dual edges joins a dual vertex of \(\Lambda^*_{s+4}(z)\) to a dual vertex outside \(\Lambda^*_{s'-4}(z)\). Under \(\phi_G\), all \(\omega_F\)-clusters are finite almost surely.
\end{lemma}

\begin{proof}
The last claim holds because \(\phi_G\) has no infinite cluster \cite[Theorem~1.1]{dlm} and \(\omega_F\le\omega\). Let \(C_1\) be the \(\omega_F\)-cluster of \(\pi_1\), say finite (otherwise exchange the paths). By planar duality between \(G\) and \(G^*\), the same fact as in the proof of \cite[Proposition~3.6]{iso}, there is a circuit \(\gamma\) of \(\omega_F\)-dual-open dual edges that separates \(C_1\) from \(\pi_2\). The closed square \(z+[-s,s]^2\) is connected and contains the first vertices of \(\pi_1\) and \(\pi_2\), so it meets \(\gamma\); likewise the closed complement of \(z+(-s',s')^2\) contains their last vertices and meets \(\gamma\). Dual edges have length less than \(2\), so every point of a dual edge is within distance less than \(1\) of one of its endpoints. Hence \(\gamma\) has a dual vertex in \(\Lambda^*_{s+4}(z)\) and a dual vertex outside \(\Lambda^*_{s'-4}(z)\), and it contains a dual path \(w_0,\dots,w_m\) with \(w_0\in\Lambda^*_{s+4}(z)\), \(w_m\notin\Lambda^*_{s'-4}(z)\) and \(w_1,\dots,w_{m-1}\in\Lambda^*_{s'-4}(z)\setminus\Lambda^*_{s+4}(z)\). Consecutive dual vertices are at distance less than \(2\), so all \(w_i\) have sup-distance from \(z\) in \((s+2,s'-2)\), and every point of the dual edges \(e^*\) of this path has sup-distance from \(z\) in \((s+1,s'-1)\). The primal edge \(e\) crosses \(e^*\) at the centre of their common rhombus, a point of \(e^*\), so \(e\) meets \(A\) and \(e\in F\). Hence \(\omega_F(e)=\omega(e)\), and \(e^*\) is \(\omega\)-dual-open.
\end{proof}

\begin{lemma}[Weighted one-arm ratio mixing]\label{lem:Rw}
In the setting of \cite[Proposition~3.5(iii)]{iso}, let \(\cT\) be a measurable union of clusters of \((V,\text{open edges of }\omega_{\rm out})\) contained in \(V\setminus\Lambda_{v-2}(x)\), and let \(W=W(\omega_{\rm out})\ge0\) be bounded and measurable. Then
\[
 \phi_G\bigl[X\,\one\{B\lra\cT\}\,W\bigr]=(1+\eta)\,P^B_{\infty,x}[X]\,\phi_G\bigl[\one\{B\lra\cT\}\,W\bigr],\qquad|\eta|\le2C(u/v)^c .
\]
\end{lemma}

\begin{proof}
The paragraph \emph{Infinite volume} of the proof of \cite[Proposition~3.5]{iso} shows, for each fixed \(\omega_{\rm out}\), that the conditional law of the edges of \(\Lambda_{v-2}(x)\) given \(\omega_{\rm out}\) and \(\{B\lra\cT\}\) is a mixture of laws \(P_\Theta\) over primal data \(\Theta\) at scale \(v-2\ge Ku\). By \cite[Proposition~3.5(ii)]{iso}, \(\phi_G[X\one\{B\lra\cT\}\mid\omega_{\rm out}]=(1+\eta(\omega_{\rm out}))P^B_{\infty,x}[X]\,\phi_G[B\lra\cT\mid\omega_{\rm out}]\) with \(|\eta(\omega_{\rm out})|\le C(u/(v-2))^c\le2C(u/v)^c\) (we take \(c\le1\), and \(v\ge4\)); if \(\phi_G[B\lra\cT\mid\omega_{\rm out}]=0\), both sides vanish. Multiply by \(W(\omega_{\rm out})\) and integrate. This is \cite[Lemma~2.5]{mp} with the infinite-volume paragraph of \cite{iso} in place of its square-lattice counterpart.
\end{proof}

\begin{lemma}[Factorization on \(G\)]\label{lem:factor}
Let \(1\le q\le4\). There are \(K_2\ge\max(2K,64)\) and \(c_2>0\) depending on \((G,q)\), and for each \(n\ge2\) a constant \(C_n\) depending on \((G,q,n)\), such that the following holds. Let \(d_0\in(0,1]\) and \(\rho>0\) with \(t:=(\rho/d_0)^{1/3}\le1/K_2\) and \(\delta\le\rho/u_0\). Let \(v_1,\dots,v_n\) be vertices of \(\delta G\) with \(|v_i-v_k|\ge4d_0\) for \(i\ne k\), and put \(D_k:=D(v_k,\rho)\). Then for every \(Q\in\fP^*_n\),
\[
 \phi^\delta[\cC(Q;v)]=(1+\eta_Q)\prod_{k=1}^n\theta_\delta(v_k,\rho)\ \phi^\delta[\cY(Q;D)],\qquad|\eta_Q|\le C_nt^{c_2},
\]
with \(\theta_\delta\) as in \cite[(3.2)]{iso}, for the same \(d_0\).
\end{lemma}

For \(n=2\) and \(Q=\{[2]\}\) this is \cite[Proposition~3.6]{iso}. The proof is that of \cite[Lemma~3.1]{mp} on \(\delta\Z^2\); we recall its structure and give in full the three places where it changes.

\begin{proof}
\emph{Scales.} Scale by \(N:=1/\delta\), so that \(G\) has mesh one: \(x_k:=Nv_k\), \(D_k=D(x_k,u)\subset\Lambda_u(x_k)\), with \(u:=\rho N\le u':=\rho'N\le V:=d_1N\le d_0N\), where \(\rho'=\rho^{2/3}d_0^{1/3}\) and \(d_1:=\rho^{1/3}d_0^{2/3}\). Then \(u/u'=u'/V=V/(d_0N)=t\), and \(u\ge u_0\). (The radii \(\rho,\rho',d_1\) of \cite[Lemma~3.1]{mp} are our \(u,u',V\).)

\emph{Stages.} For \(j\in\{0,\dots,n\}\) and a block \(b\) of \(Q\), the stage-\(j\) requirements of \(b\) are ``contains \(x_i\)'' for \(i\in b\) with \(i\le j\), and ``meets \(D_i\)'' for \(i\in b\) with \(i>j\). Let \(H_j\) be the event that for every block \(b\) some open cluster satisfies all stage-\(j\) requirements of \(b\). Then \(H_0=\cY(Q;D)\), \(H_n=\cC(Q;v)\) (after scaling), and each \(H_j\) is increasing. As in \cite[(3.1) and the lines after it]{mp}, it suffices to show, for each \(k\in[n]\),
\begin{equation}\label{eq:step}
 \phi_G[H_k]=(1+\eta_k)\,\theta_k\,\phi_G[H_{k-1}],\qquad\theta_k:=\theta_\delta(v_k,\rho),\qquad|\eta_k|\le C_0t^{c_2}:
\end{equation}
since \(1+\eta_k\ge0\), the product over \(k\) differs from \(1\) by at most \(2nC_0t^{c_2}\) if \(nC_0t^{c_2}\le1\), and by at most \((1+C_0)^nnC_0t^{c_2}\) otherwise. Fix \(k\), put \(x:=x_k\), and let \(a\) be the block of \(Q\) that contains \(k\).

\emph{Far requirements.} The requirements at indices \(i\ne k\) are called far. For \(i\ne k\), \(|x_i-x|_\infty\ge4d_0N/\sqrt2>2.8\,d_0N\) and \(D_i\subset\Lambda_u(x_i)\) with \(u=t^3d_0N\le d_0N/8\), so every set named in a far requirement lies outside \(\Lambda_{2d_0N}(x)\).

\emph{Change 1: the margin.} Let \(\omega_{\rm out}\) be the configuration of \(E\setminus E(\Lambda_V(x))\), and call the clusters of \((V,\text{open edges of }\omega_{\rm out})\) the \(\omega_{\rm out}\)-clusters. By \cite[(2.1)]{iso}, every vertex of \(\Lambda_{V-2}(x)\) has all its edges in \(E(\Lambda_V(x))\), so it is an isolated \(\omega_{\rm out}\)-cluster; on \(\delta\Z^2\) the corresponding box is \(\Lambda_{d_1-\delta}(x)\). Define, as in \cite[proof of Lemma~3.1]{mp}: \(W:=\one\{\)for every block \(b\ne a\), some \(\omega_{\rm out}\)-cluster satisfies all requirements of \(b\}\); \(\cT_a:=\) the union of the \(\omega_{\rm out}\)-clusters that satisfy all far requirements of \(a\); \(\widetilde H_{k-1}:=\{W=1\}\cap\{D_k\lra\cT_a\}\) and \(\widetilde H_k:=\{W=1\}\cap\{x\lra\cT_a\}\). Since \(|a|\ge2\), the block \(a\) has a far requirement, which no vertex of \(\Lambda_{V-2}(x)\) satisfies; so \(\cT_a\subset V\setminus\Lambda_{V-2}(x)\). The events \(W\), \(\widetilde H_{k-1}\), \(\widetilde H_k\) are increasing and \(\widetilde H_j\subset H_j\) for \(j\in\{k-1,k\}\); these facts do not involve the graph \cite[proof of Lemma~3.1]{mp}.

\emph{FKG.} \(\phi_G\) is a limit of finite-volume random-cluster measures \cite[Theorem~1.1]{dlm}, \cite[Section~2.2]{iso}, so it is positively associated on cylinder events. The events \(H_j\), \(\widetilde H_j\) and \(X_x\cap\widetilde H_{k-1}\) below are increasing limits of increasing cylinder events (the required paths lie in \(\Lambda_L\), \(L\to\infty\)), and the dual events below are decreasing cylinder events; so \(\phi_G[I\cap J]\le\phi_G[I]\,\phi_G[J]\) for each such increasing \(I\) and decreasing \(J\).

\emph{Change 2, Step 1: \(\phi_G[H_j\setminus\widetilde H_j]\le Ct^{c_1}\phi_G[H_j]\) for \(j\in\{k-1,k\}\).} As in \cite[proof of Lemma~3.1, Step~1]{mp}, on \(H_j\setminus\widetilde H_j\) there are a block and two vertices realizing far requirements of it that lie in one open cluster but in distinct \(\omega_{\rm out}\)-clusters \(K_1\ne K_2\). An open path from \(K_1\) to \(K_2\) uses an edge of \(E(\Lambda_V(x))\), so each \(K_i\) contains an \(\omega_{\rm out}\)-open path from a vertex of \(\Lambda_V(x)\) to its chosen vertex, which lies outside \(\Lambda_{2d_0N}(x)\). Apply Lemma~\ref{lem:dual} with \(z:=x\), \(s:=2V\), \(s':=2d_0N-1\) and \(F:=E\setminus E(\Lambda_V(x))\): the edges of \(E(\Lambda_V(x))\) lie in the convex square \(x+[-V,V]^2\), so \(F\) contains every edge that meets \(A\); the \(\omega_F\)-clusters are the \(\omega_{\rm out}\)-clusters; and \(s+16\le s'\) because \(d_0N\ge64V\) and \(V\ge u_0\ge4\). So the decreasing event \(\cV_1\) of a dual-open path from \(\Lambda^*_{2V+4}(x)\) to the outside of \(\Lambda^*_{2d_0N-5}(x)\) occurs. By \cite[Corollary~3.2(c)]{iso} with \(r:=2V+4\ge s_0(4)\) and \(R:=d_0N\ge4r\), \(\phi_G[\cV_1]\le Ct^{c_1}\), and by FKG \(\phi_G[H_j\setminus\widetilde H_j]\le\phi_G[H_j]\,\phi_G[\cV_1]\).

\emph{Step 2: replacing the point by the disc.} Let \(X_x:=\{x\lra\partial\Lambda_{u'}(x)\text{ by a path of }E(\Lambda_{u'}(x))\}\). A path from \(x\) to \(\cT_a\subset V\setminus\Lambda_{V-2}(x)\) leaves \(\Lambda_{u'}(x)\), and its part up to its first vertex of \(\partial\Lambda_{u'}(x)\) uses edges of \(E(\Lambda_{u'}(x))\); also \(x\in D_k\). So \(\widetilde H_k\subset X_x\cap\widetilde H_{k-1}\). On \((X_x\cap\widetilde H_{k-1})\setminus\widetilde H_k\) the cluster of \(x\) contains a path from \(x\) to \(\partial\Lambda_{u'}(x)\subset V\setminus\Lambda_{u'-2}(x)\), and a different open cluster contains a path from \(D_k\subset x+[-u,u]^2\) to \(\cT_a\). Lemma~\ref{lem:dual} with \(F:=E\), \(s:=2u\) and \(s':=u'/2\) (here \(s+16\le s'\) since \(u'\ge64u\) and \(u\ge4\)) gives a dual-open path from \(\Lambda^*_{2u+4}(x)\) to the outside of \(\Lambda^*_{u'/2-4}(x)\). By \cite[Corollary~3.2(c)]{iso} with \(r:=2u+4\) and \(R:=u'/2-4\), which satisfy \(R\ge4r\) because \(u'\ge64u\) and \(u\ge4\), its probability is at most \(Ct^{c_1}\), and by FKG
\[
 \phi_G[\widetilde H_k]\in\bigl[1-Ct^{c_1},\,1\bigr]\cdot\phi_G[X_x\cap\widetilde H_{k-1}].
\]
(This is the step \emph{Replacing the point by the disc} of the proof of \cite[Proposition~3.6]{iso}, with margins made explicit.)

\emph{Change 3, Step 3: ratio mixing around \(x\) itself.} Apply Lemma~\ref{lem:Rw} with centre \(x\), inner scale \(u'\ge u\ge u_0\), \(B:=D_k\subset\Lambda_{u'}(x)\), \(X:=\one_{X_x}\), a function of \(E(\Lambda_{u'}(x))\), outer scale \(v:=V\), target \(\cT_a\) and weight \(W\). Its hypotheses hold: \(\cT_a\) and \(W\) are functions of \(\omega_{\rm out}\), \(\cT_a\) is a union of \(\omega_{\rm out}\)-clusters contained in \(V\setminus\Lambda_{V-2}(x)\), and \(V-2\ge V/2\ge Ku'\) because \(u'/V=t\le1/(2K)\) and \(V\ge4\). The factor is \(P^{D_k}_{\infty,x}[X_x]=\theta_\delta(v_k,\rho)\) by the definition \cite[(3.2)]{iso}, the law being taken around \(x\) itself; the appeal to translation invariance in \cite[proof of Lemma~3.1, Step~3]{mp} is not needed. Hence
\[
 \phi_G[X_x\cap\widetilde H_{k-1}]=\bigl(1+O(t^c)\bigr)\,\theta_k\,\phi_G[\widetilde H_{k-1}].
\]

\emph{Combination.} Step~1 for \(j=k\) and \(j=k-1\), Step~2 and Step~3 give \eqref{eq:step} with \(c_2:=\min(c_1,c)\), once \(K_2\) is so large that \(Ct^{c_1}\le\frac12\) for \(t\le1/K_2\).
\end{proof}

\begin{remark}
Only the absence of singletons in \(Q\) is used, through \(|a|\ge2\). No arm exponent, quasi-multiplicativity or translation invariance enters.
\end{remark}

\section{Parity and M\"obius inversion}\label{sec:parity}

\begin{lemma}\label{lem:parity}
Let \(v_1,\dots,v_n\) be distinct vertices of \(\delta G\), \(n\ge2\).
\begin{enumerate}
\item[(a)] \(\E[S(v_1)\cdots S(v_n)]=\sum_{\Pi\text{ even}}\phi^\delta[\cG(\Pi;v)]\), the sum running over the even partitions of \([n]\); it is empty, and the expectation vanishes, if \(n\) is odd.
\item[(b)] For every \(\Pi\in\fP^*_n\), \(\one_{\cG(\Pi;v)}=\sum_{Q\ge\Pi}\mu(\Pi,Q)\,\one_{\cC(Q;v)}\) pointwise, and every \(Q\ge\Pi\) lies in \(\fP^*_n\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Given \(\omega\), \(\E[S(v_1)\cdots S(v_n)\mid\omega]=\prod_C\E[\sigma_C^{n_C}]\) with \(n_C:=\#\{i:v_i\in C\}\), which is \(1\) if every \(n_C\) is even and \(0\) otherwise; the partition of \([n]\) induced by the clusters is then even, and conversely. This is the argument of \cite[p.~3]{cx}; it does not involve the graph. (b) This is \cite[Lemma~3.3]{mp}, whose proof does not involve the graph: with \(\pi_\omega\) the partition induced by the open clusters of the \(v_i\), \(\cC(Q;v)=\{\pi_\omega\ge Q\}\) and \(\cG(\Pi;v)=\{\pi_\omega=\Pi\}\), and \(\mu\) inverts the triangular system \(\one_{\cC(Q;v)}=\sum_{\Pi'\ge Q}\one_{\cG(\Pi';v)}\).
\end{proof}

\section{Multi-disc limits}\label{sec:limits}

Throughout this section \(q=4\), \(n\ge2\), \(Q\in\fP^*_n\), \(x_1,\dots,x_n\) are distinct, \(d:=\min_{i\ne j}|x_i-x_j|\), \(0<\rho<d/2\), and
\[
 D_0:=\min(d-2\rho,\,2\rho).
\]
Since \(K(\ell)\) meets \(B\) only if \(B\) meets \(\Int\ell\cup\ell\), which lies in the convex hull of \(\ell\), a discrete or continuum loop good for \((a;c,r)\) has diameter at least \(\min_{i\ne j\in a}|c_i-c_j|-2r\); for \((a;x,\rho)\) this is at least \(d-2\rho\ge D_0\).

\subsection{Transfer for several discs}

\begin{lemma}[Transfer]\label{lem:transfer}
Let \(R\) be admissible, \(\eps_0\in(0,\min(1,D_0/4)]\) rational, and \(\cM:=\{L\in\Gamma:L\subset B_R,\ \diam L\ge\eps_0\}\). Assume that the conclusions of \cite[Lemma~5.3]{iso} hold for \((w,r)=(x_j,\rho)\), \(j\in[n]\). Let \(\lambda_n\) and \(\psi_n\colon\cM\to\lambda_n\) be as in \cite[Lemma~6.2]{iso}, satisfying its conditions (i)--(iii). Then for all sequences \(c^n_j\to x_j\) (\(j\in[n]\)) and \(r_n\to\rho\) there is \(n_1\) such that for \(n\ge n_1\):
\begin{enumerate}
\item[(a)] for \(L,L'\in\cM\) with \(L\subset B_{R-2}\): if \(L'\) is a child of \(L\) and \(\diam L'\ge D_0\), then \(\psi_n(L')\) is a child of \(\psi_n(L)\); if \(\psi_n(L')\) is a child of \(\psi_n(L)\), then \(L'\) is a child of \(L\);
\item[(b)] for every \(a\subset[n]\) with \(|a|\ge2\), a loop \(\ell\in\lambda_n\) with \(\ell\subset B_{R-2}\) is good for \((a;c^n,r_n)\) if and only if \(\ell=\psi_n(L)\) for some \(L\subset B_{R-2}\) that is good for \((a;x,\rho)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Step~0 and part~(a) of the proof of \cite[Lemma~6.2]{iso} do not involve the discs and hold verbatim with our \(D_0\); part~(a) uses only \(D_0-2\kappa_n>3\eps_0\), which holds for \(n\) large since \(\eps_0\le D_0/4\).

\emph{One disc.} The first paragraph of the proof of \cite[Lemma~6.2(b)]{iso} treats one disc \(B_\rho(x)\) and uses only: \cite[Lemma~5.3]{iso} at \((x,\rho)\) and its stability; part~(a) for a child \(L'\) of \(L\) with \(B_\rho(x)\subset\Int L'\), which has \(\diam L'\ge2\rho\ge D_0\); and condition~(iii) for a discrete child containing \(B_{r_n}(a_n)\), which has diameter at least \(2r_n>3\eps_0\), as \(3\eps_0\le3D_0/4<2\rho\). These hold for each disc \(B_\rho(x_j)\), \(j\in[n]\). So for every \(L\in\cM\) with \(L\subset B_{R-2}\) and every \(j\in[n]\), for \(n\) large, \(K(\psi_n(L))\) meets \(B_{r_n}(c^n_j)\) if and only if \(K(L)\) meets \(B_\rho(x_j)\).

\emph{Blocks.} Let \(L\subset B_{R-2}\) be good for \((a;x,\rho)\). Then \(\diam L\ge D_0\ge\eps_0\), so \(L\in\cM\), and by the previous paragraph \(\psi_n(L)\), which lies in \(B_{R-2}\) by Step~0, is good for \((a;c^n,r_n)\) for \(n\) large. Conversely, a loop \(\ell\subset B_{R-2}\) of \(\lambda_n\) that is good for \((a;c^n,r_n)\) has \(\diam\ell\ge\min_{i\ne j\in a}|c^n_i-c^n_j|-2r_n\), which tends to a limit at least \(d-2\rho\ge D_0\ge4\eps_0\); so \(\diam\ell>3\eps_0\) for \(n\) large, \(\ell=\psi_n(L)\) with \(L\in\cM\) by (iii), \(L\subset B_{R-2}\) by Step~0, and \(L\) is good for \((a;x,\rho)\) by the previous paragraph. Since \(\cM\), \([n]\) and the set of blocks are finite, one \(n_1\) serves all.
\end{proof}

\subsection{The square lattice}

\begin{proposition}\label{prop:SQ}
Assume \textup{(H2)}, and let \(c^\delta_j\to x_j\) for \(j\in[n]\). Then \(Y^{\Sq}_\delta(Q;c^\delta,\rho)\to Y_Q(\rho;x)\). The function \(\rho\mapsto Y_Q(\rho;x)\) is non-decreasing and continuous on \((0,d/2)\); \(Y_Q(\rho;\cdot)\) is invariant under translations and rotations applied to all \(x_j\) at once; and \(Y_Q(\rho;x)\ge Y_{\{[n]\}}(\rho;x)>0\).
\end{proposition}

This extends \cite[Proposition~6.3]{iso}, whose proof (Steps~A--D) we follow.

\begin{proof}
\emph{Step A: properties of \(Y_Q\).} ``\(K(L)\) meets \(B\)'' is monotone in \(B\), so \(N_\rho(Q;x)\) is non-decreasing in \(\rho\). \(N_\rho(Q;x)\) is defined from \(\Gamma\) and the discs in a way that commutes with translations and rotations (the colour classes are those of the loop tree, which these maps preserve), and \(\Gamma\) is invariant in law under translations and rotations \cite[(C2)]{iso}, \cite[Theorem~A.1]{mww}; this gives the invariance.

For continuity at \(\rho\in(0,d/2)\), fix \(\eta>0\) with \(\rho\pm\eta\in(0,d/2)\) and \(M'\) with \(\overline B_{\rho+\eta}(x_j)\subset B_{M'}\) for every \(j\). A loop good for \((a;x,\rho'')\), for some block \(a\) and some \(\rho''\in[\rho-\eta,\rho+\eta]\), has diameter at least \(d-2\rho-2\eta>0\). Either it meets \(\overline B_{M'}\), and there are finitely many such loops \cite[Proposition~5.2]{iso}, or it avoids \(\overline B_{M'}\). In the latter case, for \(j\in a\) the disc \(B_{\rho''}(x_j)\), which is not in \(\Ext L\) and does not meet \(L\), lies in \(\Int L\); so \(\overline B_{M'}\subset\Int L\), and no child of \(L\) surrounds \(\overline B_{M'}\), since it would contain \(B_{\rho''}(x_j)\) in its interior. So \(L\) is the innermost loop surrounding \(\overline B_{M'}\) \cite[Lemma~5.4(c)]{iso}. Thus finitely many loops are good for some block at some \(\rho''\) near \(\rho\). For each of them and each \(j\), \cite[Lemma~5.3]{iso} at \((x_j,\rho)\), applied to the loop and to its at most one child containing \(x_j\) in its interior (children have disjoint interiors), shows that ``\(K(L)\) meets \(B_{\rho''}(x_j)\)'' does not depend on \(\rho''\) for \(\rho''\) close to \(\rho\). \(N_{\rho''}(Q;x)\) is a function of these finitely many indicators, so \(N_{\rho''}(Q;x)\to N_\rho(Q;x)\) almost surely as \(\rho''\to\rho\), and \(\E N_{\rho''}\to\E N_\rho\) by bounded convergence (\(N\le2\)).

A loop good for \(([n];x,\rho)\) is good for every block of \(Q\), so \(N_\rho(Q;x)\ge N_\rho(\{[n]\};x)\) and \(Y_Q(\rho;x)\ge Y_{\{[n]\}}(\rho;x)\). Positivity of the latter is Step~D.

\emph{Step B: convergence of the type count.} For \(\rho'\in(0,d/2)\) and centres \(c^\delta\to x\) let
\[
 N^\delta(Q;\rho'):=\sum_{\tau\in\{\mathrm p,\mathrm d\}}\ \prod_{a\in Q}\one\{\text{some cluster of kind }\tau\text{ of }\phi^\delta_{\Sq}\text{ has a vertex in }B_{\rho'}(c^\delta_j)\text{ for every }j\in a\},
\]
where dual clusters have dual vertices. We claim \(\E N^\delta(Q;\rho')\to\E N_{\rho'}(Q;x)\). Let \(\delta\to0\) along a sequence; passing to a subsequence we are in \cite[Setup~5.1]{iso}, and write \(\delta_n\), \(c^n\). Let \(D_0(\rho')\) be \(D_0\) with \(\rho'\) in place of \(\rho\). Fix an admissible \(R\ge4\) and a rational \(\eps_0\le\min(1,D_0(\rho')/4)\). For a radius \(r\) let
\[
 N^{(R)}_n(Q;r):=\sum_\tau\prod_{a\in Q}\one\{\text{some loop }\ell\subset B_{R-2}\text{ of }\cL_n\text{ of type }\tau\text{ is good for }(a;c^n,r)\},
\]
and let \(N^{(R)}_{\rho'}(Q)\) be defined as \(N_{\rho'}(Q;x)\) with only the loops \(L\subset B_{R-2}\) counted. Let \(M:=\max_j|x_j|+\rho'+1\), and let \(\Cross_n\) be the event of a primal or a dual path at mesh \(\delta_n\) from \(B_M\) to \(\C\setminus B_{R-3}\).

\emph{Sandwich.} We have
\[
 N^{(R)}_n(Q;\rho'-3\delta_n)\le N^{\delta_n}(Q;\rho')\le N^{(R)}_n(Q;\rho')+2\,\one\{\Cross_n\},
\]
factor by factor for each \((\tau,a)\). If a loop \(\ell\subset B_{R-2}\) of type \(\tau\) is good for \((a;c^n,\rho'-3\delta_n)\), its cluster \(C(\ell)\) is of kind \(\tau\) and has a vertex in each \(B_{\rho'}(c^n_j)\), \(j\in a\), by \cite[Lemma~4.1(c)]{iso}, second claim. Conversely, if a cluster \(C\) of kind \(\tau\) has a vertex in each \(B_{\rho'}(c^n_j)\), \(j\in a\), its outer loop has type \(\tau\) and is good for \((a;c^n,\rho')\) by \cite[Lemma~4.1(c)]{iso}, first claim; if that loop is not contained in \(B_{R-2}\), then \(C\) has a vertex within \(3\delta_n\) of \(\C\setminus B_{R-2}\) \cite[Lemma~4.1(b)]{iso} and a vertex in \(B_M\), so \(\Cross_n\) occurs. Always \(N^{\delta_n}\le2\). By \cite[Corollary~3.2(c)]{iso} on \(\Sq\), primal and dual, \(\PP[\Cross_n]\le C(M/R)^{c_1}\) uniformly in \(n\), as in \cite[proof of Proposition~6.3, Step~B]{iso}.

\emph{Stability.} Apply Lemma~\ref{lem:transfer} (with \(\rho'\) in place of \(\rho\)) with \(\lambda_n=\cL_n\), \(\psi_n=\ell_n\), for which \cite[Proposition~6.1]{iso} gives (i)--(iii), and \(r_n\in\{\rho'-3\delta_n,\rho'\}\); the null-event hypothesis holds almost surely. For \(n\) large and every block \(a\), the loops \(\ell\subset B_{R-2}\) of \(\cL_n\) that are good for \((a;c^n,r_n)\) are exactly the \(\ell_n(L)\), \(L\in\cU_a:=\{L\in\Gamma:L\subset B_{R-2}\text{ good for }(a;x,\rho')\}\).

\emph{Types and colours for all blocks at once.} Let \(\cU:=\bigcup_{a\in Q}\cU_a\), a finite subset of \(\cM\), since each \(L\in\cU\) has \(\diam L\ge D_0(\rho')\ge\eps_0\) and \(L\subset B_{R-2}\). For each pair \((L_1,L_2)\in\cU^2\) let \(A(L_1,L_2)\) be a common ancestor and \(\mathcal P(L_1,L_2)\) the path from \(L_1\) up to \(A(L_1,L_2)\) and down to \(L_2\) in the loop tree \cite[Lemma~5.4(b)]{iso}. It is finite, and its loops are \(L_1\), \(L_2\) and ancestors of them, so they have diameter at least \(\min(\diam L_1,\diam L_2)\ge D_0(\rho')\) \cite[Lemma~5.4(a)]{iso} and lie in \(\Int A(L_1,L_2)\cup A(L_1,L_2)\). Choose, for the realization at hand, one admissible rational \(R'\ge R\) with \(A(L_1,L_2)\subset B_{R'-2}\) for all of the finitely many pairs. \cite[Proposition~6.1]{iso} holds almost surely for all rational windows at once and partners are unique, so the partner map of the window \((R',\eps_0)\) extends that of \((R,\eps_0)\). Lemma~\ref{lem:transfer}(a) in the window \(R'\) shows that, for \(n\) large, the partners of consecutive loops of every \(\mathcal P(L_1,L_2)\) are parent and child; so the partners of \(\mathcal P(L_1,L_2)\) form a path of the same length in the discrete loop forest. Types alternate between parent and child \cite[Lemma~4.1(a)]{iso}, and so do colours. Hence, for \(n\) large and all \((L_1,L_2)\in\cU^2\) simultaneously, \(\ell_n(L_1)\) and \(\ell_n(L_2)\) have the same type if and only if \(L_1\) and \(L_2\) have the same colour. If \(\cU=\varnothing\), both counts below vanish. Otherwise fix \(L_0\in\cU\) and let \(\beta_n\) be the bijection from the two colour classes to \(\{\mathrm p,\mathrm d\}\) that sends the colour of \(L_0\) to the type of \(\ell_n(L_0)\). Then the type of \(\ell_n(L)\) is \(\beta_n\) of the colour of \(L\), for every \(L\in\cU\): one global choice serves all blocks. Therefore, for \(n\) large,
\begin{align*}
 N^{(R)}_n(Q;r_n)&=\sum_\tau\prod_{a\in Q}\one\{\exists L\in\cU_a:\ \ell_n(L)\text{ has type }\tau\}\\
 &=\sum_\tau\prod_{a\in Q}\one\{\exists L\in\cU_a\cap\beta_n^{-1}(\tau)\}=N^{(R)}_{\rho'}(Q),
\end{align*}
reindexing the sum by \(\fc=\beta_n^{-1}(\tau)\). This holds almost surely, for \(r_n=\rho'-3\delta_n\) and for \(r_n=\rho'\).

\emph{Conclusion.} By the sandwich and bounded convergence,
\[
 \E N^{(R)}_{\rho'}(Q)\le\liminf_n\E N^{\delta_n}(Q;\rho')\le\limsup_n\E N^{\delta_n}(Q;\rho')\le\E N^{(R)}_{\rho'}(Q)+2C(M/R)^{c_1}.
\]
As \(R\to\infty\) along admissible rationals, each indicator ``some \(L\in\fc\) with \(L\subset B_{R-2}\) is good for \((a;x,\rho')\)'' increases to the same indicator without the restriction, since good loops are bounded; so \(N^{(R)}_{\rho'}(Q)\uparrow N_{\rho'}(Q;x)\). This proves the claim along the subsequence, and the limit does not depend on it.

\emph{Step C: types by self-duality.} \(N^\delta(Q;r)=\one\{\cY^{\rm p}\}+\one\{\cY^{\rm d}\}\), where \(\cY^{\rm p}\), respectively \(\cY^{\rm d}\), is the event that for every block some primal cluster has vertices, respectively some dual cluster has dual vertices, in all discs of the block. By self-duality (Section~\ref{sec:conventions}), \(\phi^\delta_{\Sq}[\cY^{\rm d}]=Y^{\Sq}_\delta(Q;c-\delta h,r)\), and \(B_{r-\delta}(c_j)\subset B_r(c_j-\delta h)\subset B_{r+\delta}(c_j)\). Since \(Y^{\Sq}_\delta(Q;\cdot,\cdot)\) is non-decreasing in each disc,
\[
 2Y^{\Sq}_\delta(Q;c^\delta,r-\delta)\le\E N^\delta(Q;r)\le2Y^{\Sq}_\delta(Q;c^\delta,r+\delta).
\]
For \(\rho^-<\rho<\rho^+\) in \((0,d/2)\) and \(\delta\) small this gives \(\frac12\E N^\delta(Q;\rho^-)\le Y^{\Sq}_\delta(Q;c^\delta,\rho)\le\frac12\E N^\delta(Q;\rho^+)\). By Step~B the limit points of \(Y^{\Sq}_\delta(Q;c^\delta,\rho)\) lie in \([Y_Q(\rho^-;x),Y_Q(\rho^+;x)]\), and by the continuity of Step~A, \(Y^{\Sq}_\delta(Q;c^\delta,\rho)\to Y_Q(\rho;x)\).

\emph{Step D: positivity.} By \cite[Corollary~3.2(a),(b)]{iso} and FKG, as in \cite[proof of Proposition~6.3, Step~D]{iso} with \(n\) discs, an open circuit around each \(c^\delta_j\) inside \(B_\rho(c^\delta_j)\) and a bounded number, depending on \(x\) and \(\rho\), of rectangle crossings joining these circuits occur together with probability at least \(c(x,\rho)>0\), uniformly in small \(\delta\). This event lies in the event defining \(Y^{\Sq}_\delta(\{[n]\};c^\delta,\rho)\), so by Step~C, \(Y_{\{[n]\}}(\rho;x)\ge c(x,\rho)>0\).
\end{proof}

\subsection{Comparison of \texorpdfstring{\(G\)}{G} with the square lattice}

\begin{proposition}\label{prop:CQ}
Assume \textup{(H1)} and \textup{(H2)}, and let \(c^\delta_j\to x_j\) for \(j\in[n]\). Then \(Y^G_\delta(Q;c^\delta,\rho)-Y^{\Sq}_\delta(Q;c^\delta,\rho)\to0\).
\end{proposition}

\begin{proof}
\emph{Coupling.} We use the coupling of the proof of \cite[Proposition~6.4]{iso} and its claim, which concern loops only: along a subsequence of any sequence \(\delta\to0\), almost surely, for every admissible \(R\ge4\) and rational \(\eps_0\in(0,1]\), for \(n\) large every \(\ell_n(L)\), \(L\in\cM\), has a unique \(G\)-partner \(\ell^G_n(L)\) (a loop of \(\omega^n_G\) at oriented distance less than \(\beta_n\)); \(L\mapsto\ell^G_n(L)\) is injective; every loop of \(\omega^n_G\) in \(B_{R-2}\) with diameter at least \(3\eps_0\) is some \(\ell^G_n(L)\); \(\ell^G_n(L)\) has the orientation of \(\ell_n(L)\); and \(\du(\ell^G_n(L),L)<\beta_n+\eps_n\). So \(\psi_n:=\ell^G_n\) satisfies (i)--(iii) of \cite[Lemma~6.2]{iso} on \(G\), and Lemma~\ref{lem:transfer} applies to it.

\emph{Blocks.} Fix an admissible \(R\ge4\), a rational \(\eps_0\le\min(1,D_0/4)\), and \(M:=\max_j|x_j|+\rho+1\). For \(H\in\{G,\Sq\}\) let \(\cY^H_n\) be the event defining \(Y^H_{\delta_n}(Q;c^n,\rho)\); let \(\widetilde\cY^H_n\) be the event that for every block \(a\) some open cluster with a vertex in \(B_\rho(c^n_j)\) for every \(j\in a\) has its outer loop in \(B_{R-2}\); and let \(F^H_n(r)\) be the event that for every block \(a\) some loop \(\ell\subset B_{R-2}\) of type~p of \(\omega^n_H\) is good for \((a;c^n,r)\). Block by block, as in \cite[proof of Proposition~6.4]{iso},
\[
 0\le\one\{\cY^H_n\}-\one\{\widetilde\cY^H_n\}\le\one\{\Cross^H_n\},\qquad\one\{F^H_n(\rho-3\delta_n)\}\le\one\{\widetilde\cY^H_n\}\le\one\{F^H_n(\rho)\},
\]
where \(\Cross^H_n\) is the event of an open path of \(\omega^n_H\) from \(B_M\) to \(\C\setminus B_{R-3}\), of probability at most \(C(M/R)^{c_1}\) by \cite[Corollary~3.2(c)]{iso} on \(H\). Indeed, \(\widetilde\cY^H_n\subset\cY^H_n\); on \(\cY^H_n\setminus\widetilde\cY^H_n\) some block has a realizing cluster whose outer loop is not in \(B_{R-2}\), and that cluster has a vertex within \(3\delta_n\) of \(\C\setminus B_{R-2}\) \cite[Lemma~4.1(b)]{iso} and a vertex in \(B_M\); \(F^H_n(\rho-3\delta_n)\subset\widetilde\cY^H_n\) by \cite[Lemma~4.1(c)]{iso}, second claim, since a loop of type~p is the outer loop of a primal cluster; and \(\widetilde\cY^H_n\subset F^H_n(\rho)\) by \cite[Lemma~4.1(c)]{iso}, first claim.

By Lemma~\ref{lem:transfer}(b) on \(\Sq\) (with \(\psi_n=\ell_n\)) and on \(G\) (with \(\psi_n=\ell^G_n\)), for \(n\) large, \(r_n\in\{\rho-3\delta_n,\rho\}\) and every block \(a\), the loops in \(B_{R-2}\) good for \((a;c^n,r_n)\) are the \(\ell_n(L)\) on \(\Sq\) and the \(\ell^G_n(L)\) on \(G\), with \(L\in\cU_a:=\{L\in\Gamma:L\subset B_{R-2}\text{ good for }(a;x,\rho)\}\). Type~p means clockwise, and \(\ell^G_n(L)\) and \(\ell_n(L)\) have the same orientation; this is a property of each loop separately, so no common-ancestor argument is needed on \(G\). Hence
\[
 F^G_n(r_n)=F^{\Sq}_n(r_n)=\bigcap_{a\in Q}\{\exists L\in\cU_a:\ \ell_n(L)\text{ is clockwise}\},
\]
and \(\one\{\widetilde\cY^G_n\}=\one\{\widetilde\cY^{\Sq}_n\}\) for \(n\) large, almost surely. By bounded convergence,
\[
 \limsup_n\bigl|Y^G_{\delta_n}(Q;c^n,\rho)-Y^{\Sq}_{\delta_n}(Q;c^n,\rho)\bigr|\le2C(M/R)^{c_1},
\]
and \(R\to\infty\) gives the claim along the subsequence. Every sequence \(\delta\to0\) has such a subsequence.
\end{proof}

\begin{corollary}\label{cor:YG}
Assume \textup{(H1)} and \textup{(H2)}, and let \(c^\delta_j\to x_j\) for \(j\in[n]\). Then \(Y^G_\delta(Q;c^\delta,\rho)\to Y_Q(\rho;x)\).
\end{corollary}

\begin{proof}
Combine Propositions~\ref{prop:SQ} and~\ref{prop:CQ}.
\end{proof}

\section{Proofs of Theorem~\ref{thm:patterns} and Theorem~\ref{thm:main}(a)}\label{sec:proofs}

\begin{proposition}\label{prop:PC}
Assume \textup{(H1)} and \textup{(H2)}. Let \(q=4\) and \(G\), \(T\), \(e\), \((t_\delta)\), \(a_\delta\) be as in Theorem~\ref{thm:main}. Let \(n\ge2\), \(Q\in\fP^*_n\), let \(x_1,\dots,x_n\) be distinct, and let \(v^\delta_i\to x_i\) be vertices of \(\delta G\). Then
\[
 \lim_{\delta\to0}\frac{\phi^\delta[\cC(Q;v^\delta)]}{\prod_{k=1}^na_\delta(v^\delta_k)}=\lim_{\rho\to0}\frac{Y_Q(\rho;x)}{Y(0,e_1;\rho)^{n/2}}=P_C(Q;x);
\]
both limits exist, and the common value lies in \((0,\infty)\) and depends only on \((Q,x)\). \(P_C(Q;\cdot)\) is invariant under translations and rotations applied to all \(x_i\) at once.
\end{proposition}

\begin{proof}
Let \(d:=\min_{i\ne j}|x_i-x_j|\), \(d_0:=\min(d,1)/5\), and let \(K_2\) be as in Lemma~\ref{lem:factor} at \(q=4\). Fix \(\rho\in(0,d_0)\) with \((\rho/d_0)^{1/3}\le1/K_2\). For \(\delta\) small, \(|v^\delta_i-v^\delta_j|\ge4d_0\) for \(i\ne j\), \(|\delta t_\delta|\ge4d_0\) (since \(|\delta t_\delta|\to1\ge5d_0\)), and \(\delta\le\rho/u_0\). Write \(v=v^\delta\). Lemma~\ref{lem:factor} with \(D_k=D(v_k,\rho)\) gives
\[
 \phi^\delta[\cC(Q;v)]=(1+\eta_Q)\prod_{k=1}^n\theta_\delta(v_k,\rho)\ Y^G_\delta(Q;v,\rho),\qquad|\eta_Q|\le C_n(\rho/d_0)^{c_2/3}.
\]
\cite[Proposition~3.6]{iso} for the pair \((v_k,v_k+\delta t_\delta)\), with the same \(d_0\), hence the same \(\rho'\), and \(\theta_\delta(v_k+\delta t_\delta,\rho)=\theta_\delta(v_k,\rho)>0\) (as \(t_\delta\in T\)), gives
\[
 a_\delta(v_k)^2=(1+\eps_k)\,\theta_\delta(v_k,\rho)^2\,Y^G_\delta(v_k,v_k+\delta t_\delta;\rho),\qquad|\eps_k|\le C(\rho/d_0)^c.
\]
Dividing, the local factors cancel exactly:
\[
 \frac{\phi^\delta[\cC(Q;v)]}{\prod_ka_\delta(v_k)}=\frac{1+\eta_Q}{\prod_k(1+\eps_k)^{1/2}}\cdot\frac{Y^G_\delta(Q;v,\rho)}{\prod_kY^G_\delta(v_k,v_k+\delta t_\delta;\rho)^{1/2}}.
\]
Let \(\delta\to0\). By Corollary~\ref{cor:YG}, as \(\rho<d_0<d/2\), \(Y^G_\delta(Q;v,\rho)\to Y_Q(\rho;x)\). By \cite[Corollary~6.5]{iso}, as \(v_k+\delta t_\delta\to x_k+e\) and \(\rho<1/2=|e|/2\), \(Y^G_\delta(v_k,v_k+\delta t_\delta;\rho)\to Y(x_k,x_k+e;\rho)\), which equals \(Y(0,e_1;\rho)>0\) by the translation and rotation invariance and the positivity in \cite[Proposition~6.3]{iso}. Put \(Z(\rho):=Y_Q(\rho;x)/Y(0,e_1;\rho)^{n/2}\in(0,\infty)\) (Proposition~\ref{prop:SQ}), and let \(U\) and \(L\) be the limit superior and the limit inferior of the left side as \(\delta\to0\). Then
\[
 (1-C'\rho^{c'})\,Z(\rho)\le L\le U\le(1+C'\rho^{c'})\,Z(\rho)
\]
for all small \(\rho\), with \(C',c'>0\) depending on \((G,n,d)\). \(U\) and \(L\) do not depend on \(\rho\), so \(U\le L(1+C'\rho^{c'})/(1-C'\rho^{c'})\to L\) as \(\rho\to0\). Hence \(U=L\), the limit as \(\delta\to0\) exists, \(Z(\rho)\to L\) as \(\rho\to0\), and \(L\in(0,\infty)\) because \(Z(\rho)\in(0,\infty)\). \(Z\) is defined from \(\Gamma\) alone, so the limit depends only on \((Q,x)\); the invariance follows from that of \(Y_Q\) (Proposition~\ref{prop:SQ}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:patterns}]
Part~(i) is Proposition~\ref{prop:PC}. For part~(ii), let \(\delta\) be so small that the \(v^\delta_i\) are distinct. By Lemma~\ref{lem:parity}(b), the ratio in (ii) is then the finite sum
\[
 \sum_{Q\ge\Pi}\mu(\Pi,Q)\,\frac{\phi^\delta[\cC(Q;v^\delta)]}{\prod_ka_\delta(v^\delta_k)},
\]
with all \(Q\in\fP^*_n\); apply (i) to each term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
For \(\delta\) small the \(v^\delta_i\) are distinct. By Lemma~\ref{lem:parity}(a) and Theorem~\ref{thm:patterns}(ii), applied to the even partitions, which lie in \(\fP^*_n\),
\[
 \frac{\E\bigl[S(v^\delta_1)\cdots S(v^\delta_n)\bigr]}{\prod_ia_\delta(v^\delta_i)}=\sum_{\Pi\text{ even}}\frac{\phi^\delta[\cG(\Pi;v^\delta)]}{\prod_ia_\delta(v^\delta_i)}\longrightarrow\sum_{\Pi\text{ even}}\ \sum_{Q\ge\Pi}\mu(\Pi,Q)\,P_C(Q;x)=F_n(x).
\]
By Theorem~\ref{thm:patterns}(i), \(F_n\) depends only on \(x\) and is invariant under translations and rotations.
\end{proof}

\section{Identification through (CX): proof of Theorem~\ref{thm:main}(b)}\label{sec:Z}

Assume (H1), (H2) and (CX); by Remark~\ref{rem:hyp-use}, (H1) is not used, since only \(G=\Sq\) enters. The lattice \(\Sq\) has periods in \(\Z^2\), and \((1,1)\in T(\Sq)\). Fix an even \(n\) and distinct \(x_1,\dots,x_n\).

For \(\delta>0\) put \(\delta':=\delta/\sqrt2\) and let \(\mathsf R\) be the rotation \(z\mapsto e^{-i\pi/4}z\). By \cite[Proposition~7.1, Step~1]{iso}, \emph{``\(\delta\Z^2\) is the image of \((\delta/\sqrt2)\Sq\) under the rotation \(z\mapsto e^{-i\pi/4}z\), and both carry the edge parameter \(2/3\), so \(\phi_{\delta\Z^2}\) is the image of \(\phi^{\delta/\sqrt2}_{\Sq}\).''} The measure \(\phi_{\delta\Z^2}\) is the critical measure with \(p=2/3\) of \cite{cx}. The rotation \(\mathsf R\) maps open clusters to open clusters, so the fuzzy spins correspond as well: for vertices \(w_1,\dots,w_n\) of \(\delta\Z^2\),
\[
 \E_\delta\bigl[S(w_1)\cdots S(w_n)\bigr]=\E^{\delta'}_{\Sq}\bigl[S(\mathsf R^{-1}w_1)\cdots S(\mathsf R^{-1}w_n)\bigr],
\]
where \(\E^{\delta'}_{\Sq}\) refers to the fuzzy spins on \(\delta'\Sq\).

\emph{Points.} Put \(w_i:=(x_i)_\delta\) and \(v'_i:=\mathsf R^{-1}w_i=e^{i\pi/4}(x_i)_\delta\), a vertex of \(\delta'\Sq\). Then \(v'_i\to x'_i:=e^{i\pi/4}x_i\), and the \(x'_i\) are distinct.

\emph{Reference vector.} Every closest point of \(\delta\Z^2\) to \((1,0)\) lies on the horizontal axis, so \((1,0)_\delta=(\delta m_\delta,0)\) with an integer \(m_\delta\) and \(|\delta m_\delta-1|\le\delta/2\). Put \(t'_{\delta'}:=m_\delta(1,1)\in T(\Sq)\). Then \(\delta't'_{\delta'}=\mathsf R^{-1}(\delta m_\delta,0)\to e:=(1,1)/\sqrt2\), and \(|e|=1\).

\emph{Normalization.} With \(a^{\Sq}_{\delta'}\) the normalization \eqref{eq:a} on \(\delta'\Sq\) for \((t'_{\delta'})\), for every vertex \(v'=\mathsf R^{-1}w\) of \(\delta'\Sq\), using translation invariance of \(\phi_{\delta\Z^2}\) under \(\delta\Z^2\) and \((0,0)_\delta=0\),
\begin{align*}
 a^{\Sq}_{\delta'}(v')^2&=\phi^{\delta'}_{\Sq}[v'\lra v'+\delta't'_{\delta'}]=\phi_{\delta\Z^2}[w\lra w+(\delta m_\delta,0)]\\
 &=\phi_{\delta\Z^2}[0\lra(1,0)_\delta]=\E_\delta\bigl[S_{(0,0)_\delta}S_{(1,0)_\delta}\bigr]=2\varrho(\delta).
\end{align*}

\emph{Conclusion.} Hence
\[
 \frac{\E_\delta\bigl[S_{(x_1)_\delta}\cdots S_{(x_n)_\delta}\bigr]}{(2\varrho(\delta))^{n/2}}=\frac{\E^{\delta'}_{\Sq}\bigl[S(v'_1)\cdots S(v'_n)\bigr]}{\prod_ia^{\Sq}_{\delta'}(v'_i)}.
\]
As \(\delta\to0\), the right side tends to \(F_n(x')=F_n(x)\) by Theorem~\ref{thm:main}(a) on \(G=\Sq\) with the reference vector \(e\), and by rotation invariance. Since \(\varrho(\delta)^{-n/2}=2^{n/2}(2\varrho(\delta))^{-n/2}\), the left side tends to \(2^{-n/2}\sum_{\xi}\prod_{i<j}|x_i-x_j|^{\xi_i\xi_j/4}\), the sum over \(\xi\in\{-1,+1\}^n\) with \(\sum_i\xi_i=0\), by (CX). So \(F_n(x)\) equals this sum, and by Theorem~\ref{thm:main}(a) so does \(L_G(x)\) on every \(G\). For \(n=2\) the sum has the two terms \(\xi=\pm(1,-1)\), and \(F_2(x)=|x_1-x_2|^{-1/4}\), in agreement with \cite[Theorem~1.1]{iso}. \qed

\section{The value from nested CLE\texorpdfstring{\(_4\)}{4}}\label{sec:cle}

In this section we prove Theorem~\ref{thm:cle}, and from it Theorem~\ref{thm:main}(b) under (H1), (H2) and (AL). Throughout, \(n\ge2\) is even, \(x_1,\dots,x_n\in\R^2\) are distinct, \(d:=\min_{i\ne j}|x_i-x_j|\), \(0<\rho<d/2\), \(B_i:=B_\rho(x_i)\), and \(\nu_i\) is the uniform probability measure on the circle \(\partial B_i\). A Jordan curve \(L\) \emph{surrounds} a set \(A\) if \(A\subset\Int L\). For a simply connected domain \(D\ne\C\) and \(z\in D\), \(\CR(z,D)\) is the conformal radius of \(D\) seen from \(z\), and \(G_D\) is the Green function of \(D\), normalized by \(G_D(z,w)=-\log|z-w|+\log\CR(w,D)+o(1)\) as \(z\to w\) \cite[Section~2.1]{als}. For a domain \(D\), \(\Gamma_D\) is the nested CLE\(_4\) in \(D\): its loops of generation one form a CLE\(_4\) in \(D\), and given the loops of generation at most \(k\), those of generation \(k+1\) are independent CLE\(_4\)'s in the interiors of the loops of generation \(k\) \cite[Section~3.1]{kw}. \(\Sigma_n(x)>0\) is as in Theorem~\ref{thm:cle}. For \(z\in\R^2\) and \(0<r<s\), \(\mathsf O_z(r,s)\) for the event that no loop \(L\) of \(\Gamma\) satisfies \(L\subset B_s(z)\) and \(\overline B_r(z)\subset\Int L\); \(\mathsf O:=\mathsf O_0\). The same notation is used for \(\Gamma_D\) when \(\overline B_s(z)\subset D\).

\subsection{Continuum inputs}\label{sec:cle-inputs}

Besides the statements of \cite{iso} listed in Section~\ref{sec:inputs}, we use the following, at the versions cited.

\begin{itemize}
\item \emph{Constructions of CLE\(_4\).} For \(\kappa\in(8/3,4]\), the loop ensembles traced by branching SLE\(_\kappa\) and the CLE\(_\kappa\) of the Markovian characterization and of the loop-soup construction coincide \cite[Abstract and Section~8]{sw}. So the statements of \cite{ssw} and \cite{mww} below apply to the CLE\(_4\) of \cite{sw,kw}, and to \(\Gamma\), the full-plane nested CLE\(_4\) of \cite{kw} \cite[Section~5]{iso}.
\item \emph{Restriction} \cite[p.~16]{sw}: \emph{``Suppose that \(U\) is a simply connected subset of the unit disc. Define \(I=I(\Gamma,U)=\{j\in J:\gamma_j\not\subset U\}\) and \(J^*=J^*(\Gamma,U)=J\setminus I=\{j\in J:\gamma_j\subset U\}\). Define the (random) set \(U^*=U^*(U,\Gamma)=U\setminus\bigcup_{j\in I}\mathrm{int}(\gamma_j)\).''} \emph{``This set \(U^*\) is a (not necessarily simply connected) open subset of \(U\)''}, and \emph{``The restriction property is that (for all \(U\)), the conditional law of \((\gamma_j,j\in J^*)\) given \(U^*\) (or alternatively given the family \((\gamma_j,j\in I)\)) is \(P_{U^*}\)''}, the law of independent CLE's in the components of \(U^*\). Since \(U^*\) is open, \(\mathrm{int}(\gamma_j)\) is the loop together with its interior. By \cite[p.~18, item~5]{sw}, \emph{``The restriction property continues to hold if we replace the simply connected domain \(U\) [\dots] with the union \(U\) of countably many disjoint simply connected domains \(U_i\)''}. CLE\(_4\) has the restriction property \cite[Theorem~1.1, p.~5]{sw}.
\item \emph{Nested and full-plane CLE\(_4\)} \cite{kw}. \cite[Section~3.1, item~3, p.~11]{kw}: \emph{``if we focus only the loops that surround the origin \((\gamma_1,\gamma_2,\dots)\) [\dots] we get a Markov chain [\dots] the successive jumps of the log-conformal radii. These are i.i.d.\ positive random variables''}. \cite[Proposition~4, p.~13]{kw}: \emph{``For any \(D\) and \(D'\), it is possible to couple the nested CLEs in \(D\) and in \(D'\) in such a way that almost surely: There almost surely exists an \(n_0\) such that the two nested CLEs coincide inside the loop \(\gamma_{n_0}\)''}, and, for the index \(\bar m\) of that proof, \emph{``\(P(\rho(\gamma_{\bar m})<\min(\rho(D),\rho(D'))-x)\to0\) as \(x\to\infty\), uniformly with respect to all choices of \(D\) and \(D'\)''} \cite[p.~13]{kw}, where \(\rho(\cdot)\) is the logarithm of the conformal radius seen from the origin. \cite[Section~3.2, pp.~13--14]{kw}: \emph{``it is possible to couple the nested CLE in \(n\mathbb U\) with the nested CLE in \(n'\mathbb U\), so that with a large probability (that tends to 1 when \(n,n'\to\infty\)) they coincide inside the disc of radius \(r\)''}, and \emph{``The above convergence enables to define the full-plane nested CLE (started from \(\infty\)) to be the law on nested loops in the entire plane that coincide with the limit inside each disc of radius \(r\).''} Hence, for an event \(E\) determined by the set of loops contained in \(B_r\), \(\PP_\Gamma[E]=\lim_{m\to\infty}\PP_{\Gamma_{m\mathbb U}}[E]\): the coupling makes the laws of these sets Cauchy in total variation, and \(\Gamma\) has their limit law.
\item \emph{Conformal radii} \cite{ssw}. \cite[Proposition~1, p.~2]{ssw}: \emph{``For \(z\in D\) and \(k=1,2,3,\dots\), define \(B^z_k:=\log\CR(A^z_{k-1},z)-\log\CR(A^z_k,z)\). For any fixed \(z\), the \(B^z_k\)'s are i.i.d.\ random variables''}, where \(A^z_k\) is the interior of the \(k\)-th loop surrounding \(z\) and \(A^z_0=D\). \cite[Theorem~1, p.~3]{ssw}: \emph{``the density function for \(B^z_k\) is \((d/dx)\Pr[B^z_k<x]=-f_\kappa(x)\cos(4\pi/\kappa)\exp((\kappa-4)^2x/(8\kappa))\)''}, with \(f_\kappa\) the density of the exit time of standard Brownian motion from \((-2\pi/\sqrt\kappa,2\pi/\sqrt\kappa)\), and \cite[(3), p.~2]{ssw}: \emph{``\(\E[\exp(\lambda B^z_k)]=-\cos(4\pi/\kappa)/\cos(\pi\sqrt{(1-4/\kappa)^2+8\lambda/\kappa})\), for \(\lambda\) satisfying \(\mathrm{Re}\,\lambda<1-2/\kappa-3\kappa/32\)''}. At \(\kappa=4\), \(B:=B^z_1\) has the law of the exit time of standard Brownian motion from \((-\pi,\pi)\), \(\mathsf m(\lambda):=\E[e^{\lambda B}]=1/\cos(\pi\sqrt{2\lambda})<\infty\) for \(\lambda<1/8\), and the classical series \(\PP[B>t]=\frac4\pi\sum_{k\ge0}\frac{(-1)^k}{2k+1}e^{-(2k+1)^2t/8}\), whose terms alternate and decrease, gives \(\frac{8}{3\pi}e^{-t/8}\le\PP[B>t]\le\frac4\pi e^{-t/8}\) for \(t\ge0\).
\item \emph{Nesting} \cite{mww}. \cite[Theorem~A.1, p.~34]{mww}: \emph{``Full-plane CLE\(_\kappa\) is invariant under scalings, translations, and rotations.''} \cite[Corollary~2.2, p.~7]{mww}: \emph{``If \(D\subsetneq\C\) is a simply connected domain, \(z\in D\), and \(f:\mathbb D\to D\) is a conformal map sending \(0\) to \(z\), then the inradius \(\mathrm{inrad}(z;D):=\inf_{w\in\C\setminus D}|z-w|\) and the conformal radius \(\CR(z;D):=|f'(0)|\) satisfy \(\mathrm{inrad}(z;D)\le\CR(z;D)\le4\,\mathrm{inrad}(z;D)\).''} With \(L^j_z\) the \(j\)-th loop of a CLE\(_\kappa\) in a proper simply connected domain surrounding \(z\), \emph{``\(J^\cap_{z,r}:=\min\{j\ge1:L^j_z\cap B(z,r)\ne\varnothing\}\)''}, \emph{``\(J^\subset_{z,r}:=\min\{j\ge1:L^j_z\subset B(z,r)\}\)''}, and \cite[Corollary~2.4, p.~7]{mww}: \emph{``\(J^\subset_{z,r}-J^\cap_{z,r}\) is stochastically dominated by \(2\widetilde N\) where \(\widetilde N\) is a geometric random variable with parameter \(p=p(\kappa)>0\) which depends only on \(\kappa\in(8/3,8)\).''} \cite[Lemma~2.5, p.~7]{mww}: \emph{``Suppose \(\{X_j\}_{j\in\N}\) are nonnegative i.i.d.\ random variables for which \(\E[X_1]>0\) and \(\E[e^{\lambda_0X_1}]<\infty\) for some \(\lambda_0>0\). Let \(S_n=\sum_{j=1}^nX_j\) and \(\tau_x=\inf\{n\ge0:S_n\ge x\}\). Then there exists \(C>0\) (depending on the law of \(X_1\) and \(\lambda_0\)) such that \(\PP[S_{\tau_x}-x\ge\alpha]\le C\exp(-\lambda_0\alpha)\) for all \(x\ge0\) and \(\alpha>0\).''}
\item \emph{The Gaussian free field} \cite[Section~2]{als}. Circle averages \cite[Section~2.1, p.~9]{als}: with \(\rho_{z,\eps}\) the uniform probability measure on \(\partial B(z,\eps)\), \emph{``the circle average process \(\phi_\eps(z):=(\phi,\rho_{z,\eps})\) is well defined and continuous in \((z,\eps)\)''}, and \(\E[\phi_\eps(z)\phi_{\eps'}(z')]=G_D(z,z')\) \emph{``if \(B(z,\eps),B(z',\eps')\subset D\) and \(|z-z'|\ge\eps+\eps'\)''}, \(=-\log(\eps\vee\eps')+\log\CR(z,D)\) \emph{``if \(z=z'\) and \(B(z,\eps)\subset D\)''}. Local sets \cite[Definition~2.2, p.~10]{als}: \emph{``A coupling \((\phi,A,\phi_A)\) between a GFF \(\phi\) in \(D\), a random closed set \(A\subset\overline D\) and a distribution \(\phi_A\) is called a local set (coupling) if \(\bullet\) the restriction of \(\phi_A\) to \(D\setminus A\) is almost surely harmonic, \(\bullet\) conditionally on \(\mathcal F_A:=\sigma(A,\phi_A)\), the field \(\phi^A:=\phi-\phi_A\) is a GFF with zero boundary conditions in \(D\setminus A\).''} Local sets are due to Schramm and Sheffield \cite{ss13}. A two-valued set \(A_{-a,b}\) \cite[Definition~2.3, pp.~10--11]{als} is a local set with \((\phi_A,f)=\int_{D\setminus A}h_Af\) for smooth compactly supported \(f\), where \(h_A\) is harmonic in \(D\setminus A\) and \(h_A-u\in\{-a,b\}\) on each component, \(u\) being the harmonic extension of the boundary values. \cite[Theorem~2.4, p.~11]{als}: \emph{``Let \(a,b>0\) satisfy \(a+b\ge2\lambda=\pi\) [\dots] Then, almost surely there exists a unique two-valued set [\dots] The boundaries of the connected components of \(D\setminus A\) define a countable collection of simple loops''}. \cite[Theorem~2.6, p.~11]{als}: \emph{``Let \(D\) be a simply connected domain and let \(\phi\) be GFF with zero boundary conditions in \(D\). The law of \(A_{-2\lambda,2\lambda}\) is that of the carpet of a CLE\(_4\). Moreover, conditionally on \(A_{-2\lambda,2\lambda}\), the labels are independent and symmetric.''} This coupling is due to Miller and Sheffield, and is written in \cite[Section~3]{as18}, as \cite{als} records; we quote it in the formulation of \cite{als}.
\item \emph{Lattice and coupling} \cite{iso}: box crossings \cite[Proposition~3.1]{iso}, circuits \cite[Corollary~3.2(a)]{iso}, the arm bound of Section~\ref{sec:inputs}, and self-duality on \(\Sq\) (Section~\ref{sec:conventions}); mixing \cite[Proposition~3.3]{iso}: \emph{``There are \(c_{\rm mix},K_0,r_0>0\) such that for \(r\ge r_0\), \(R\ge K_0r\), \(x\in\R^2\), every finite \(H\) with \(V(H)\supset\Lambda_R(x)\), every event \(A\) depending only on \(E(\Lambda_r(x))\) and every two boundary conditions \(\xi,\psi\) on \(\partial H\), \(|\phi^\psi_H[A]-\phi^\xi_H[A]|\le(r/R)^{c_{\rm mix}}\phi^\psi_H[A]\)''}; by the DLR property, for \(A\) as there and \(B\) depending only on the edges outside \(E(\Lambda_R(x))\), \(\phi_G[A\cap B]\le2\phi_G[A]\,\phi_G[B]\) once \(K_0^{c_{\rm mix}}\ge1\). Winding numbers \cite[Section~2.4]{iso}: \emph{``if \(\du(\gamma,\gamma')<\eta\) and \(\dist(z,\gamma)>\eta\), then [\dots] the winding numbers satisfy \(\mathrm{ind}(\gamma',z)=\pm\mathrm{ind}(\gamma,z)\)''}. The coupling of \cite[Setup~5.1]{iso}, in which \(\sum_n\eps_n<\infty\), so that almost surely \(\du_{\rm CN}(\cL_n,\Gamma)\le\eps_n\) for \(n\) large; then, since \(\dCN\) is two-sided, every loop \(\ell\in\cL_n\) with \(\|\ell\|_\infty<1/\eps_n\) has a loop \(L\in\Gamma\) with \(\du(\ell,L)<\eps_n\), and conversely \cite[proof of Proposition~6.1]{iso}. Local finiteness \cite[Proposition~5.2]{iso}: \emph{``For \(R\ge1\) and \(\eps_0\in(0,1]\) let \(\mathcal N(R,\eps_0)\) be the number of loops of \(\Gamma\) that meet \(\overline B_{R+1}\) and have diameter at least \(\eps_0/2\). There are \(C,c>0\), depending on \(R\) and \(\eps_0\), such that \(\PP[\mathcal N(R,\eps_0)\ge k]\le Ce^{-ck\log k}\) for all \(k\ge1\).''} Null events \cite[Lemma~5.3]{iso}: for fixed \(w\) and \(r>0\), \emph{``Almost surely no loop \(L\in\Gamma\) satisfies \(\dist(w,L)=r\)''}.
\end{itemize}

\subsection{One-arm estimates}

\begin{lemma}[The constant]\label{lem:Cstar}
Let \(\gamma_1\) be the loop surrounding \(0\) of a CLE\(_4\) in \(\mathbb D\), and \(\psi(t):=\PP[\dist(0,\gamma_1)\le t]\). Then \(\frac{8}{3\pi}t^{1/8}\le\psi(t)\le\frac4\pi(4t)^{1/8}\) for \(0<t<1/4\). Under \textup{(AL)}, \(\psi(t)=C_*t^{1/8}(1+o(1))\) as \(t\to0\), and \(\frac{8}{3\pi}\le C_*\le\frac{4^{9/8}}\pi\).
\end{lemma}

\begin{proof}
\(B:=-\log\CR(0,\Int\gamma_1)\) is \(B^0_1\) of \cite[Proposition~1]{ssw} for \(D=\mathbb D\). By \cite[Corollary~2.2]{mww}, \(\dist(0,\gamma_1)\le\CR(0,\Int\gamma_1)\le4\dist(0,\gamma_1)\), so \(\{B\ge\log(1/t)\}\subset\{\dist(0,\gamma_1)\le t\}\subset\{B\ge\log(1/(4t))\}\), and the tail bounds of Section~\ref{sec:cle-inputs} give the first claim. Under (AL), \(\{\dist(0,\gamma_1)<t\}\subset\{\dist(0,\gamma_1)\le t\}\subset\{\dist(0,\gamma_1)<t(1+\eps)\}\) for every \(\eps>0\), so \(\psi(t)t^{-1/8}\to C_*\), and the bounds pass to the limit.
\end{proof}

\begin{lemma}[One-arm upper bound]\label{lem:onearm}
For every \(\lambda<1/8\) there is \(C_\lambda\) such that \(\PP[\mathsf O_z(r,s)]\le C_\lambda(r/s)^\lambda\) for all \(z\in\R^2\) and \(0<r<s/4\).
\end{lemma}

\begin{proof}
By \cite[Theorem~A.1]{mww}, \(\PP[\mathsf O_z(r,s)]=\PP[\mathsf O(r/s,1)]\); write \(\rho:=r/s<1/4\). \(\mathsf O(\rho,1)\) is determined by the loops contained in \(B_1\), so \(\PP[\mathsf O(\rho,1)]=\lim_m\PP_{\Gamma_{m\mathbb U}}[\mathsf O(\rho,1)]\) (Section~\ref{sec:cle-inputs}). In \(m\mathbb U\) let \(\gamma_0:=\partial(m\mathbb U)\), let \(\gamma_j\) be the \(j\)-th loop surrounding \(0\), and \(T_j:=-\log\CR(0,\Int\gamma_j)\), so \(T_0=-\log m\) and the increments \(T_j-T_{j-1}\) are i.i.d.\ with the law of \(B\) \cite[Proposition~1 and Theorem~1]{ssw}. Fix \(\lambda<1/8\), \(R_1>1\) and an integer \(k\ge1\), and let \(K^{(R_1)}\) be the number of loops \(L\subset B_{R_1}\) that meet \(\overline B_1\) and have diameter at least \(1/2\).

\emph{Claim.} For \(m>R_1\), \(\mathsf O(\rho,1)\subset\{\#\{j:T_j\in(0,\ell)\}\le k\}\cup\{K^{(R_1)}>k\}\cup E_3\), where \(\ell:=\log(1/(4\rho))\) and \(E_3\) is the event that some \(\gamma_j\) has \(\CR(0,\Int\gamma_j)<1\) and \(\gamma_j\not\subset B_{R_1}\). If \(T_j\in(0,\ell)\), then \(\dist(0,\gamma_j)\ge\CR(0,\Int\gamma_j)/4>\rho\) by \cite[Corollary~2.2]{mww}, so \(\gamma_j\) surrounds \(\overline B_\rho\), and \(\gamma_j\) does not surround \(\overline B_1\), since then \(\CR(0,\Int\gamma_j)\ge1\). On \(\mathsf O(\rho,1)\), \(\gamma_j\not\subset B_1\); so \(\gamma_j\) meets \(\overline B_1\) and \(\C\setminus B_1\), and its diameter is at least \(1\). Off \(E_3\), \(\gamma_j\subset B_{R_1}\), so \(\gamma_j\) is counted by \(K^{(R_1)}\).

\emph{First event.} Let \(\tau:=\min\{j:T_j>0\}\). If at most \(k\) indices have \(T_j\in(0,\ell)\), then \(T_{\tau+k}\ge\ell\), and \(T_{\tau+k}\) is the overshoot \(T_\tau\) of the walk over \(0\) plus a sum of \(k\) fresh increments, independent of it. By \cite[Lemma~2.5]{mww} with some \(\lambda_0\in(\lambda,1/8)\), \(\PP[T_\tau\ge\alpha]\le Ce^{-\lambda_0\alpha}\) uniformly in \(m\), so \(\E[e^{\lambda T_\tau}]\le C_\lambda\), and the probability is at most \(C_\lambda \mathsf m(\lambda)^k(4\rho)^\lambda\).

\emph{Second event.} \(K^{(R_1)}\) is a function of the loops contained in \(B_{R_1}\), so \(\PP_{\Gamma_{m\mathbb U}}[K^{(R_1)}>k]\to\PP[K^{(R_1)}>k]\le\PP[\mathcal N(1,1)\ge k]\le Ce^{-ck\log k}\) \cite[Proposition~5.2]{iso}.

\emph{Third event.} If \(\gamma_j\) is as in \(E_3\), then \(\dist(0,\gamma_j)<1\), so \(j\ge J^\cap_{0,R_1}\), and \(\gamma_j\not\subset B_{R_1}\), so \(j<J^\subset_{0,R_1}\). If \(J^\subset_{0,R_1}-J^\cap_{0,R_1}<a\) for an integer \(a\ge2\), then \(j\le i+a-1\) with \(i:=J^\cap_{0,R_1}-1\); the loop \(\gamma_i\) misses \(B_{R_1}\) and surrounds \(0\), so it surrounds \(B_{R_1}\) and \(T_i\le-\log R_1\), while \(T_{i+a-1}\ge T_j>0\). With \(\sigma:=\min\{i:T_i>-\log R_1\}\) this gives \(T_{\sigma+a-1}>0\). By \cite[Corollary~2.4]{mww} and \cite[Lemma~2.5]{mww} as above,
\[
 \PP[E_3]\le\PP[2\widetilde N\ge a]+\PP[T_{\sigma+a-1}>0]\le(1-p)^{a/2-1}+C\mathsf m(1/16)^aR_1^{-1/16}.
\]
Choose \(b>0\) with \(b\log \mathsf m(1/16)\le1/32\) and \(a:=\lceil b\log R_1\rceil\). Then \(\PP[E_3]\le C\,R_1^{-\theta}\) with \(\theta:=\min(b|\log(1-p)|/2,1/32)>0\), uniformly in \(m>R_1\).

\emph{Choice of parameters.} Take \(R_1:=\rho^{-1/(8\theta)}\) and \(k:=\lceil A\log(1/\rho)/\log\log(1/\rho)\rceil\) with \(A:=1/(4c)\). Then \(Ce^{-ck\log k}\le C\rho^{1/8}\) and \(\mathsf m(\lambda)^k=\rho^{-o(1)}\) as \(\rho\to0\), so \(\PP[\mathsf O(\rho,1)]\le C_\lambda\rho^{\lambda-o(1)}+2C\rho^{1/8}\). Since \(\lambda<1/8\) is arbitrary, the lemma follows.
\end{proof}

For \(z\in\R^2\) and \(0<r<s\), let \(\mathsf A_z(r,s)\) be the event that an open path of \(\delta\Sq\) joins a vertex in \(B_r(z)\) to a vertex outside \(B_s(z)\), and \(\mathsf A^*_z(r,s)\) the same for dual-open paths and dual vertices.

\begin{lemma}[Arms and loops]\label{lem:arms}
Assume \textup{(H2)}. Let \(z\in\R^2\).
\begin{enumerate}
\item[(i)] For \(0<4r<s\), \(\limsup_{\delta\to0}\phi^\delta_{\Sq}[\mathsf A_z(r,s)]\le\PP[\mathsf O_z(2r,s/2)]\).
\item[(ii)] For \(0<8r<s\), in the coupling of \cite[Setup~5.1]{iso}, almost surely, for all \(n\) large: if \(\mathsf O_z(r,s)\) holds, then \(\mathsf A_z(4r,s/2)\cup\mathsf A^*_z(4r,s/2)\) occurs at mesh \(\delta_n\).
\end{enumerate}
\end{lemma}

\begin{proof}
By the construction of the loops on the medial lattice \cite[Section~2.3]{iso}, an open primal path never crosses a loop, and a dual-open path never crosses a loop.

(i) Let \(\delta\to0\) along a sequence realizing the limit superior; passing to a subsequence we are in \cite[Setup~5.1]{iso}. Suppose that \(\mathsf O_z(2r,s/2)\) fails: some \(L\in\Gamma\) has \(L\subset B_{s/2}(z)\) and \(\overline B_{2r}(z)\subset\Int L\). For \(n\) large, \(L\) has a loop \(\ell\in\cL_n\) with \(\du(\ell,L)<\eps_n<r\). Then \(\ell\subset B_s(z)\), and every \(w\in\overline B_r(z)\) has \(\dist(w,L)\ge r>\eps_n\), so \(w\in\Int\ell\) \cite[Section~2.4]{iso}. An open path from a vertex of \(B_r(z)\subset\Int\ell\) to a vertex outside \(B_s(z)\), which lies in \(\Ext\ell\), would cross \(\ell\). So \(\mathsf A_z(r,s)\) fails at mesh \(\delta_n\) for \(n\) large, and the reverse Fatou lemma gives the claim.

(ii) Suppose that \(\mathsf O_z(r,s)\) holds and that, for some \(n\), neither event occurs at mesh \(\delta:=\delta_n\). By planar duality on \(\delta\Sq\) there are an open circuit and a dual-open circuit, both in \(\overline B_{s/2+2\delta}(z)\setminus B_{4r-2\delta}(z)\) and both surrounding \(B_{4r-2\delta}(z)\); they are disjoint, since a primal and a dual edge cross only at a common midpoint and not both are open, so they are nested. If the dual circuit lies inside the open one, the dual-open cluster of the dual circuit does not cross the open circuit, and its outer loop \cite[Lemma~4.1(a)]{iso} lies in \(\overline B_{s/2+2\delta}(z)\) and surrounds \(B_{4r-2\delta}(z)\); otherwise the same holds for the open cluster of the open circuit. For \(n\) large, this loop \(\ell\) has a loop \(L\in\Gamma\) with \(\du(\ell,L)<\eps_n<r/2\), and if moreover \(2\delta_n<r/2\), then \(L\subset B_s(z)\) and every \(w\in\overline B_r(z)\) has \(\dist(w,\ell)>3r-2\delta_n>\eps_n\), so \(\overline B_r(z)\subset\Int L\). This contradicts \(\mathsf O_z(r,s)\).
\end{proof}

\subsection{A Gaussian free field identity}

For \(\xi\in\{-1,+1\}^n\) and a Jordan curve \(L\) put \(c_\xi(L):=\cos\bigl(\frac\pi2\sum_j\xi_j\nu_j(\Int L)\bigr)\). For a domain \(D\) containing every \(\overline B_j\), the loops of one generation of \(\Gamma_D\) have disjoint interiors, so \(\sum_L\sum_j\nu_j(\Int L)\le n\) over them; since \(|1-\cos y|\le y^2/2\), the product of the \(c_\xi(L)\) over the loops of one generation converges absolutely. Let \(P_k\) be the product of \(c_\xi(L)\) over the loops \(L\) of \(\Gamma_D\) of generation at most \(k\); then \(|P_k|\le1\).

\begin{lemma}[Circle charges]\label{lem:gff}
Let \(D\) be a bounded simply connected domain with \(\overline B_j\subset D\) for all \(j\), and \(\xi\in\{-1,+1\}^n\). Then
\[
 \lim_{k\to\infty}\E[P_k]=\prod_{j=1}^n\Bigl(\frac{\rho}{\CR(x_j,D)}\Bigr)^{1/8}\prod_{1\le i<j\le n}e^{-\xi_i\xi_jG_D(x_i,x_j)/4}.
\]
For \(n=1\) the factors \(c_\xi(L)\) lie in \([0,1]\), \(P_k\) decreases to \(\Theta:=\prod_{L\in\Gamma_D}\cos(\frac\pi2\nu_1(\Int L))\), and \(\E[\Theta]=(\rho/\CR(x_1,D))^{1/8}\).
\end{lemma}

\begin{proof}
Let \(\phi\) be a zero-boundary GFF in \(D\) and \(\varphi:=\frac12\sum_j\xi_j\nu_j\), a signed measure of finite energy. By the circle-average covariance (Section~\ref{sec:cle-inputs}; \(|x_i-x_j|\ge2\rho\)), \(\phi(\varphi)=\frac12\sum_j\xi_j\phi_\rho(x_j)\) is centred Gaussian with variance \(\frac14[\sum_j\log(\CR(x_j,D)/\rho)+2\sum_{i<j}\xi_i\xi_jG_D(x_i,x_j)]\), so \(\E[e^{i\phi(\varphi)}]=e^{-\mathrm{Var}\,\phi(\varphi)/2}\) is the right side.

Let \(A:=A_{-2\lambda,2\lambda}\), \(2\lambda=\pi\). By \cite[Definitions~2.2 and~2.3, Theorems~2.4 and~2.6]{als}, \(A\) is a local set, the boundaries of the components \(O\) of \(D\setminus A\) are the loops of a CLE\(_4\) in \(D\), \(\phi_A=h_A\) on \(D\setminus A\) with \(h_A\equiv\eps_O\pi\) on \(O\), and the labels \(\eps_O\in\{\pm1\}\) are independent and symmetric given \(A\). Each fixed point is almost surely surrounded by a loop \cite[Section~3.1]{kw}, so \(\E|\varphi|(A)=0\) and \(\varphi(A)=0\) almost surely. Let \(f_k\) be smooth mollifications of \(\varphi\). Then \(\int h_Af_k\to\int h_A\,d\varphi=\pi\sum_O\eps_O\varphi(O)\), since \(h_A\) is bounded and continuous off the \(|\varphi|\)-null set \(A\). The variables \((\phi,f_k)\) converge in \(L^2\), since \(\iint G_D(f_k-f_l)(f_k-f_l)\to0\). By the Markov decomposition \(\phi=\phi_A+\phi^A\), in which \((\phi^A,g)\) has conditional mean zero given \(\mathcal F_A\), \(\E[(\phi^A,g)^2]\le\E[(\phi,g)^2]=\iint G_Dgg\) for every test function \(g\); so \((\phi^A,f_k)\) converges in \(L^2\) as well. The conditional variance of \((\phi^A,f_k)\) is \(\iint G_{D\setminus A}f_kf_k\), which converges to \(\iint G_{D\setminus A}\,d\varphi\,d\varphi=\sum_O\iint_{O\times O}G_O\,d\varphi\,d\varphi\): \(f_k\otimes f_k\to\varphi\otimes\varphi\) weakly, \(G_{D\setminus A}\) is continuous off \(A\) and the diagonal, which are \(|\varphi|\otimes|\varphi|\)-null, and the logarithmic kernel is uniformly integrable against \(|f_k|\otimes|f_k|\). Averaging over the labels,
\[
 \E\bigl[e^{i\phi(\varphi)}\bigm|A\bigr]=\prod_O\cos(\pi\varphi(O))\cdot\exp\Bigl(-\frac12\sum_O\iint_{O\times O}G_O\,d\varphi\,d\varphi\Bigr),
\]
and \(\cos(\pi\varphi(\Int L))=c_\xi(L)\). Given \(\mathcal F_A\), the restrictions of \(\phi^A\) to the components \(O\) are independent zero-boundary GFFs in the bounded simply connected domains \(O\), and their sets \(A_{-2\lambda,2\lambda}\) are independent CLE\(_4\)'s in them; iterating produces the nested CLE\(_4\) \(\Gamma_D\), and for every \(k\)
\[
 \E\bigl[e^{i\phi(\varphi)}\bigr]=\E\bigl[P_k\,e^{-\mathrm{rem}_k/2}\bigr],\qquad\mathrm{rem}_k:=\sum_O\iint_{O\times O}G_O\,d\varphi\,d\varphi\ge0,
\]
the sum over the interiors \(O\) of the loops of generation \(k\). Since \(0\le G_O\le G_D\) on \(O\times O\), \(\mathrm{rem}_k\le\iint G_D(z,w)\one\{z,w\text{ lie inside one loop of generation }k\}\,d|\varphi|(z)\,d|\varphi|(w)\). For \(z\ne w\), only finitely many loops surround both: the loops surrounding \(z\) have \(\CR(z,\cdot)\to0\) (i.i.d.\ positive increments of \(-\log\CR\)), so they eventually meet \(B(z,|z-w|/2)\), and by \cite[Corollary~2.4]{mww} they are eventually contained in it. As \(|\varphi|\otimes|\varphi|\) does not charge the diagonal and \(\iint G_D\,d|\varphi|\,d|\varphi|<\infty\), dominated convergence gives \(\E[\mathrm{rem}_k]\to0\). Hence \(|\E[P_k]-\E[e^{i\phi(\varphi)}]|\le\E[|P_k|(1-e^{-\mathrm{rem}_k/2})]\le\frac12\E[\mathrm{rem}_k]\to0\). For \(n=1\), \(P_k\) decreases to \(\Theta\), and \(\E[P_k]\to\E[\Theta]\) by monotone convergence.
\end{proof}

\begin{corollary}[Discs]\label{cor:discs}
Let \(M\ge\max_j|x_j|+1\), \(R>2M\) and \(D_R:=B_R(0)\). Write \(\E^{D_R}[A_\xi]:=\lim_k\E^{D_R}[P_k]\). Then, uniformly in \(\rho\),
\[
 \E^{D_R}[A_\xi]=\rho^{n/8}R^{-(\sum_j\xi_j)^2/8}\prod_{i<j}|x_i-x_j|^{\xi_i\xi_j/4}\bigl(1+O(M^2/R^2)\bigr),
\]
and
\[
 \sum_{\xi:\,\sum_j\xi_j\in4\Z}\E^{D_R}[A_\xi]=\rho^{n/8}\bigl(\Sigma_n(x)+o_R(1)\bigr).
\]
\end{corollary}

\begin{proof}
\(\CR(z,D_R)=(R^2-|z|^2)/R\) and \(G_{D_R}(z,w)=\log(|R^2-z\bar w|/(R|z-w|))\). The exponent of \(R\) in Lemma~\ref{lem:gff} is \(-\frac n8-\frac14\sum_{i<j}\xi_i\xi_j=-\frac18(\sum_j\xi_j)^2\), and the terms with \(\sum_j\xi_j\ne0\) carry a factor \(R^{-2}\) at least.
\end{proof}

For \(n=2\) in a bounded domain, Aru and Lupu compute the probability that two points are close to one nested CLE\(_4\) gasket and identify it with a vertex correlator of the Gaussian free field \cite[Theorem~1.1]{al}. Lemma~\ref{lem:gff} and the arguments below give the full-plane analogue for \(n\) points and the colour-class functional \eqref{eq:NQ}.

\subsection{Charge completion}

\begin{lemma}[Charge completion]\label{lem:charge}
Let \(\fT\) be a finite rooted tree whose non-root vertices are called loops, and let each \(i\in[n]\) be placed at a vertex \(v(i)\). For a loop \(L\) let \(I_L\) be the set of \(i\) with \(v(i)\) equal to \(L\) or a descendant of \(L\); for a vertex \(v\) let \(b_v:=\{i:v(i)=v\}\) and let \(\operatorname{depth}(v)\) be the number of loops on the path from \(v\) to the root, \(v\) included. Then
\[
 \sum_{\substack{\xi\in\{-1,+1\}^n\\ \sum_j\xi_j\in4\Z}}\ \prod_{L\text{ loop}}\cos\Bigl(\frac\pi2\sum_{i\in I_L}\xi_i\Bigr)=2^{n-1}\,\one_{\mathcal B},
\]
where \(\one_{\mathcal B}:=1\) if all \(b_v\) are even and all non-empty \(b_v\) have depths of one parity, and \(\one_{\mathcal B}:=0\) otherwise.
\end{lemma}

\begin{proof}
Put \(S_L:=\sum_{i\in I_L}\xi_i\equiv|I_L|\pmod2\). If some \(|I_L|\) is odd, the product vanishes; and all \(|I_L|\) are even if and only if all \(b_v\), \(v\) a loop, are even. If \(\sum_j\xi_j\in4\Z\), then \(n\) is even, and so is the root block. So we may assume that all blocks are even; then \(t_v:=\frac12\sum_{i\in b_v}\xi_i\in\Z\), \(\cos(\pi S_L/2)=(-1)^{S_L/2}\), \(S_L/2=\sum_{v\le L}t_v\) (the sum over \(L\) and its descendants), and \(\prod_L(-1)^{S_L/2}=\prod_v(-1)^{t_v\operatorname{depth}(v)}\). With \(\one\{\sum_vt_v\text{ even}\}=\frac12(1+(-1)^{\sum_vt_v})\), the sum factorizes over the blocks, and for a block \(b\) and an integer \(m\), \(\sum_{\xi\in\{\pm1\}^b}(-1)^{m\sum_b\xi_i/2}=(i^m+i^{-m})^{|b|}\), which is \(2^{|b|}\) if \(m\) is even (\(|b|\) is even) and \(0\) if \(m\) is odd and \(b\ne\varnothing\). So the sum is \(\frac12\cdot2^n\bigl(\one\{\text{all non-empty blocks at even depth}\}+\one\{\text{all at odd depth}\}\bigr)\).
\end{proof}

\subsection{Decomposition at a separation scale}\label{sec:decomp}

Let \(K_0\ge1\) be the constant of \cite[Proposition~3.3]{iso}. Fix \(r_*\in(0,d/(8K_0+8)]\) and \(k_0\ge10K_0\), put \(M:=\max_j|x_j|+r_*+1\), and let \(0<\rho<r_*/k_0\). Let \(\mathcal O:=\C\setminus\bigcup_iB_{r_*}(x_i)\); the discs \(B_{r_*}(x_i)\) are disjoint.

Let \(R>2M\). In \(\Gamma_{D_R}\) let \(\fM\) be the set of loops that meet \(\mathcal O\). A loop not in \(\fM\) lies, with its interior, in one disc \(B_{r_*}(x_i)\), so the parent of a loop of \(\fM\) is in \(\fM\), and \(\fT:=\fM\cup\{\partial D_R\}\) is a tree rooted at \(\partial D_R\). For \(\gamma\in\fT\) let \(V_\gamma:=\Int\gamma\) (\(V_{\partial D_R}:=D_R\)), \(U_\gamma:=V_\gamma\cap\bigcup_iB_{r_*}(x_i)\), and
\[
 U^*_\gamma:=U_\gamma\setminus\bigcup\{L\cup\Int L:\ L\in\fM\text{ a child of }\gamma\}.
\]
The components of \(U_\gamma\) and of \(U^*_\gamma\) are simply connected: if a Jordan curve \(c\) lies in such a component, then \(c\) lies in one disc \(B_{r_*}(x_i)\), and \(\Int c\) lies in \(V_\gamma\) and in that disc; a removed set \(L\cup\Int L\) disjoint from \(c\) and meeting \(\Int c\) would lie in \(\Int c\subset B_{r_*}(x_i)\), which is impossible as \(L\) meets \(\mathcal O\). Let \(L^*_i\) be the innermost element of \(\fT\) surrounding \(x_i\); it exists, since the loops surrounding \(x_i\) are eventually contained in \(B_{r_*}(x_i)\) \cite[Corollary~2.4]{mww}. Let \(U_i\) be the component of \(U^*_{L^*_i}\) containing \(x_i\), and \(\CR_i:=\CR(x_i,U_i)\).

\begin{lemma}[Decomposition]\label{lem:decomp}
Conditionally on \(\fM\), the families \(\cL_O\) of loops of \(\Gamma_{D_R}\) contained in \(O\), where \(O\) ranges over the components of the sets \(U^*_\gamma\), \(\gamma\in\fT\), are independent, and \(\cL_O\) is a nested CLE\(_4\) in \(O\). Every loop not in \(\fM\) lies in exactly one such \(O\).
\end{lemma}

The structure of this decomposition, with clusters that reach the complement of discs of a fixed radius and local domains around the points, is that of \cite[Proposition~4.3]{al}.

\begin{proof}
At \(\gamma\in\fT\), the children of \(\gamma\) form a CLE\(_4\) in \(V_\gamma\) \cite[Section~3.1]{kw}, and the children not contained in \(U_\gamma\) are exactly the children in \(\fM\): a child lies in \(V_\gamma\), and it lies in \(U_\gamma\) if and only if it misses \(\mathcal O\), since it cannot meet two disjoint discs without meeting \(\mathcal O\). By the restriction property with \cite[p.~18, item~5]{sw}, applied to the union \(U_\gamma\) of disjoint simply connected domains, conditionally on the children of \(\gamma\) in \(\fM\) the other children form independent CLE\(_4\)'s in the components of \(U^*_\gamma\). Their descendants form independent nested CLE\(_4\)'s inside them, and given all children of \(\gamma\), the nested CLE\(_4\)'s inside different children are independent; so the loops of \(\Gamma_{D_R}\) in the components of \(U^*_\gamma\) form independent nested CLE\(_4\)'s there, conditionally independent of the nested CLE\(_4\)'s inside the children of \(\gamma\) in \(\fM\), which generate the rest of \(\fM\). Exploring \(\fT\) generation by generation, the joint law of the loops of \(\fM\) of generation at most \(k\) and the families \(\cL_O\) at the vertices of generation less than \(k\) is the claimed one for every \(k\), and the monotone class theorem gives the lemma. A loop \(\ell\notin\fM\) has a first ancestor-or-self outside \(\fM\), whose parent \(\gamma\) is in \(\fT\); then \(\ell\) lies in \(U_\gamma\), and outside \(L\cup\Int L\) for the children \(L\in\fM\) of \(\gamma\), so in \(U^*_\gamma\). The sets \(U^*_\gamma\), \(\gamma\in\fT\), are disjoint.
\end{proof}

Let \(\cE\) be the event that no loop of \(\fM\) meets \(\bigcup_iB_{k_0\rho}(x_i)\). On \(\cE\): \(B_{k_0\rho}(x_i)\subset U_i\), since this disc lies in \(B_{r_*}(x_i)\cap\Int L^*_i\) and outside the sets \(L\cup\Int L\) of the children \(L\in\fM\) of \(L^*_i\), which do not surround \(x_i\); so \(\CR_i\ge k_0\rho\); every \(L\in\fM\) has \(\nu_j(\Int L)=\one\{L\text{ surrounds }x_j\}\); and every component \(O\ne U_1,\dots,U_n\) misses \(\bigcup_jB_{k_0\rho}(x_j)\). Let \(\mathrm{Arms}_i\) be the event that no loop of \(\cL_{U_i}\) surrounds \(\overline B_i\), and \(\mathrm{Arms}:=\bigcap_i\mathrm{Arms}_i\). On \(\cE\) put
\[
 P_{\fM}(\xi):=\prod_{L\in\fM}\cos\Bigl(\frac\pi2\sum_{j:\,L\text{ surrounds }x_j}\xi_j\Bigr),
\]
a product with finitely many factors different from \(1\).

\begin{lemma}[Local factors]\label{lem:local}
In \(\Gamma_{D_R}\):
\begin{enumerate}
\item[(a)] On \(\cE\), \(P_k\to P_{\fM}(\xi)\prod_i\Theta_i\) almost surely, where \(\Theta_i:=\prod_{L\in\cL_{U_i}}\cos(\frac\pi2\nu_i(\Int L))\in[0,1]\) does not depend on \(\xi\), and \(\E[\one_\cE P_{\fM}(\xi)\prod_i\Theta_i\mid\fM]=\one_\cE P_{\fM}(\xi)\prod_i(\rho/\CR_i)^{1/8}\).
\item[(b)] Assume \textup{(AL)}. Then \(\PP[\mathrm{Arms}\cap\cE\mid\fM]=\one_\cE\prod_iC_*(\rho/\CR_i)^{1/8}(1+\eta_i)\) with \(|\eta_i|\le\eta(k_0)\), where \(\eta(k_0)\to0\) as \(k_0\to\infty\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On \(\cE\), the factors \(c_\xi(L)\) are: for \(L\in\fM\), those of \(P_{\fM}(\xi)\), and only the finitely many loops of \(\fM\) surrounding some \(x_j\) give factors different from \(1\); for \(L\in\cL_{U_i}\), \(\cos(\frac\pi2\xi_i\nu_i(\Int L))=\cos(\frac\pi2\nu_i(\Int L))\in[0,1]\), since \(L\cup\Int L\subset B_{r_*}(x_i)\); and \(1\) for the loops of the other components, whose interiors lie in them. So \(P_k\) converges, monotonically after finitely many generations, to the stated limit. By Lemma~\ref{lem:decomp} and Lemma~\ref{lem:gff} with \(n=1\) in the bounded simply connected domain \(U_i\supset\overline B_i\), \(\E[\Theta_i\mid\fM]=(\rho/\CR_i)^{1/8}\), independently over \(i\).

(b) A loop surrounding \(\overline B_i\) surrounds \(x_i\), so \(\mathrm{Arms}_i\) is the event that the outermost loop \(\gamma_1\) of \(\cL_{U_i}\) surrounding \(x_i\) meets \(\overline B_i\). Let \(f\colon U_i\to\mathbb D\) be conformal with \(f(x_i)=0\), and \(r:=\rho/\CR_i\le1/k_0\le1/10\). The Koebe growth theorem for \(f^{-1}\), \(|w|\CR_i/(1+|w|)^2\le|f^{-1}(w)-x_i|\le|w|\CR_i/(1-|w|)^2\), gives \(\overline B_{r(1-3r)}\subset f(\overline B_i)\subset\overline B_{r(1+3r)}\): indeed \(s/(1+s)^2>r\) for \(s=r(1+3r)\), as \(7r+6r^2+9r^3<1\), \(s\mapsto s/(1+s)^2\) increases on \([0,1]\), and \(t/(1-t)^2\le r\) for \(t=r(1-3r)\). By conformal invariance and Lemma~\ref{lem:decomp}, \(\PP[\mathrm{Arms}_i\mid\fM]\in[\psi(r(1-3r)),\psi(r(1+3r))]\) on \(\cE\), with \(\psi\) as in Lemma~\ref{lem:Cstar}, and the events \(\mathrm{Arms}_i\) are conditionally independent. By Lemma~\ref{lem:Cstar}, \(\psi(t)=C_*t^{1/8}(1+o(1))\), and \(\eta(k_0):=\sup_{0<r\le1/k_0}\max_\pm|\psi(r(1\pm3r))/(C_*r^{1/8})-1|\) tends to \(0\).
\end{proof}

\subsection{The link with the colour classes}

In \(\Gamma\) define \(\fM\), \(L^*_i\), \(U_i\), \(\CR_i\), \(\cE\) and \(\mathrm{Arms}\) in the same way, with \(\fT:=\fM\) (every \(x_i\) is surrounded by loops of \(\fM\)). In \(\Gamma\) and in \(\Gamma_{D_R}\), let \(\Pi_*\) be the partition of \([n]\) with \(i\sim j\) if and only if \(L^*_i=L^*_j\), and let \(\cH\) be the event that \(\Pi_*\) is even and every path in \(\fT\) between two of the \(L^*_i\) has even length. In \(\Gamma\) the second condition says that all \(L^*_i\) lie in one colour class.

\begin{lemma}[Link]\label{lem:link}
In \(\Gamma\), on \(\cE\), for every \(Q\in\fP^*_n\): on \(\mathrm{Arms}\), \(N_\rho(Q;x)\) is \(1\) if \(Q\le\Pi_*\) and all \(L^*_i\) lie in one colour class, and \(0\) otherwise; off \(\mathrm{Arms}\), \(N_\rho(Q;x)=0\). Hence, on \(\cE\),
\[
 \sum_{\Pi\text{ even}}\ \sum_{Q\ge\Pi}\mu(\Pi,Q)\,N_\rho(Q;x)=\one_\cH\one_{\mathrm{Arms}}\quad\text{almost surely}.
\]
In \(\Gamma_{D_R}\), on \(\cE\), \(\sum_{\xi:\,\sum_j\xi_j\in4\Z}P_{\fM}(\xi)=2^{n-1}\one_\cH\).
\end{lemma}

\begin{proof}
A loop good for a block \(a\) with \(|a|\ge2\) is in \(\fM\): \(K(L)\) meets \(B_j\) only if \(B_j\) meets \(L\cup\Int L\), and for \(L\notin\fM\) this set lies in one disc \(B_{r_*}(x_i)\), which meets only \(B_i\).

On \(\cE\cap\mathrm{Arms}_i\), \(K(L^*_i)\) meets \(B_i\): \(\overline B_i\subset\Int L^*_i\), and no child \(L'\) of \(L^*_i\) has \(B_i\subset\Int L'\). Indeed, children in \(\fM\) do not surround \(x_i\); a child in \(\cL_{U_i}\) does not surround \(\overline B_i\), and \(B_i\subset\Int L'\) with \(L'\) touching \(\partial B_i\) would give \(\dist(x_i,L')=\rho\), a null event \cite[Lemma~5.3]{iso}; children in other components miss \(B_{k_0\rho}(x_i)\) and their interiors lie in those components. No other loop of \(\fM\) has \(K(L)\) meeting \(B_i\): a loop of \(\fM\) surrounding \(x_i\) other than \(L^*_i\) is a strict ancestor of \(L^*_i\), and its child towards \(L^*_i\) surrounds \(\overline B_i\); a loop of \(\fM\) not surrounding \(x_i\) has \(\overline B_i\subset\Ext L\) on \(\cE\). So on \(\cE\cap\mathrm{Arms}\) a block \(a\) has a good loop in the colour class \(\fc\) if and only if the \(L^*_i\), \(i\in a\), coincide and lie in \(\fc\); taking the product over the blocks of \(Q\), each \(i\) lying in some block, and summing over \(\fc\) gives the first formula.

On \(\cE\setminus\mathrm{Arms}_i\), some \(\ell\in\cL_{U_i}\) surrounds \(\overline B_i\). A loop \(L\) with \(K(L)\) meeting \(B_i\) is \(\ell\), a descendant of \(\ell\), or an ancestor of \(\ell\); a strict ancestor has a child surrounding \(\overline B_i\), and a loop neither an ancestor nor a descendant of \(\ell\) has \(L\cup\Int L\) disjoint from \(\Int\ell\supset B_i\). So these loops are \(\ell\) and its descendants, which are not in \(\fM\); the block of \(Q\) containing \(i\) has no good loop, and \(N_\rho(Q;x)=0\).

M\"obius: \(\sum_{\Pi\text{ even}}\sum_{\Pi\le Q\le\Pi_*}\mu(\Pi,Q)=\sum_{\Pi\text{ even}}\one\{\Pi=\Pi_*\}=\one\{\Pi_*\text{ even}\}\).

For the last claim apply Lemma~\ref{lem:charge} to the finite tree formed by \(\partial D_R\) and the loops of \(\fM\) surrounding some \(x_j\), with \(v(i):=L^*_i\). For a loop \(L\) of this tree, \(I_L=\{i:L\text{ surrounds }x_i\}\), so the left side of Lemma~\ref{lem:charge} is \(\sum_\xi P_{\fM}(\xi)\); the blocks \(b_v\) are the blocks of \(\Pi_*\), and the depth parities of the \(L^*_i\) agree if and only if all paths between them have even length.
\end{proof}

\subsection{Transfer to the plane, and the remainder}

Let \(\Gamma^{(M)}\) be the set of loops meeting \(\overline B_M\), and let \(V_*\) be the innermost element of \(\fT\) surrounding \(\overline B_M\): the root \(\partial D_R\) or a loop of \(\fM\) in \(\Gamma_{D_R}\), and a loop of \(\fM\) in \(\Gamma\).

\begin{lemma}[Plane]\label{lem:plane}
For every bounded measurable \(F\), \(\E^{D_R}[F(\Gamma^{(M)})]\to\E_\Gamma[F(\Gamma^{(M)})]\) as \(R\to\infty\). The indicators of \(\cE\), \(\mathrm{Arms}\cap\cE\), \(\cH\cap\cE\) and \(\mathsf O_{x_j}(\rho,r_*)\), and the variables \(\one_\cE\CR_i\), are the same measurable functions of \(\Gamma^{(M)}\) in \(\Gamma_{D_R}\) and in \(\Gamma\).
\end{lemma}

\begin{proof}
By \cite[Proposition~4, p.~13]{kw}, \(\Gamma_{D_R}\) and \(\Gamma_{D_{R'}}\), \(R'>R\), can be coupled so that they coincide inside a common loop \(\gamma_{\bar m}\) surrounding \(0\) with \(\PP[\log\CR(0,\Int\gamma_{\bar m})<\log R-x]\to0\) as \(x\to\infty\), uniformly in \(R,R'\). If \(\CR(0,\Int\gamma_{\bar m})>4M\), then \(\overline B_M\subset\Int\gamma_{\bar m}\) \cite[Corollary~2.2]{mww}, and every loop meeting \(\overline B_M\) is a strict descendant of \(\gamma_{\bar m}\), so \(\Gamma^{(M)}\) coincides. Hence the laws of \(\Gamma^{(M)}\) under \(\Gamma_{D_R}\) are Cauchy in total variation. Their limit agrees with the law of \(\Gamma^{(M)}\) under \(\Gamma\) on the events determined by \(\{L\in\Gamma^{(M)}:L\subset B_r\}\), \(r<\infty\) (Section~\ref{sec:cle-inputs}); these events form an algebra generating the \(\sigma\)-field of \(\Gamma^{(M)}\), so the limit is the law under \(\Gamma\).

Measurability. Every quantity listed concerns the discs \(B_{r_*}(x_i)\subset B_{M-1}\). (i) A loop of \(\fM\) surrounding \(x_i\) and missing \(\overline B_M\) surrounds \(\overline B_M\), so it is \(V_*\) or an ancestor of \(V_*\); hence \(L^*_i\) is the innermost loop of \(\fM\cap\Gamma^{(M)}\) surrounding \(x_i\), or \(V_*\) if there is none. (ii) A loop strictly inside the tree path between two elements \(L_1,L_2\) of \(\Gamma^{(M)}\cup\{V_*\}\) is a strict ancestor of one of them, say \(L_1\), below their lowest common ancestor. If it missed \(\overline B_M\), then \(L_1\ne V_*\), and as it surrounds \(L_1\), which meets \(\overline B_M\), it would surround \(\overline B_M\); then it would surround every loop meeting \(\overline B_M\), hence \(L_2\) if \(L_2\in\Gamma^{(M)}\), and it would lie strictly between \(L_1\) and \(V_*\) if \(L_2=V_*\), contradicting the choice of \(V_*\). So the path lies in \(\Gamma^{(M)}\cup\{V_*\}\), and path lengths, colour comparisons and \(\Pi_*\) are read off the nesting of \(\Gamma^{(M)}\), with \(V_*\) adjoined as the top vertex. (iii) The children in \(\fM\) of \(L^*_i\) that matter for \(U_i\) are those meeting \(B_{r_*}(x_i)\), which lie in \(\Gamma^{(M)}\); if \(L^*_i=V_*\), the children of \(V_*\) meeting \(\overline B_M\) are the loops of \(\fM\cap\Gamma^{(M)}\) contained in no other loop of \(\fM\cap\Gamma^{(M)}\). (iv) On \(\cE\), \(\mathrm{Arms}_i\) fails if and only if some loop not in \(\fM\) surrounds \(\overline B_i\): such a loop lies in \(B_{r_*}(x_i)\), its first ancestor-or-self outside \(\fM\) surrounds \(x_i\) and has parent \(L^*_i\), so it lies in \(U_i\). The event \(\mathsf O_{x_j}(\rho,r_*)\) concerns loops in \(B_{r_*}(x_j)\). In \(\Gamma_{D_R}\), \(V_*\) may be the root, which the definitions of \(\cE\), \(U_i\), \(\mathrm{Arms}\) and \(\cH\) use only as a vertex of \(\fT\).
\end{proof}

\begin{lemma}[Remainder]\label{lem:remainder}
Assume \textup{(H2)}. For fixed \(k_0\) and \(r_*\), \(\PP_\Gamma[\cE^c\cap\bigcap_j\mathsf O_{x_j}(\rho,r_*)]=o(\rho^{n/8})\) as \(\rho\to0\). Moreover, if \(\bigcap_j\mathsf O_{x_j}(\rho,r_*)\) fails, then in \(\Gamma_{D_R}\) \(P_k=0\) for all large \(k\), and in \(\Gamma\) \(N_\rho(Q;x)=0\) for every \(Q\in\fP^*_n\).
\end{lemma}

\begin{proof}
Second claim: a loop \(\ell\subset B_{r_*}(x_j)\) surrounding \(\overline B_j\) has \(\nu_j(\Int\ell)=1\) and \(\nu_i(\Int\ell)=0\) for \(i\ne j\), so \(c_\xi(\ell)=\cos(\pm\pi/2)=0\); and as in the proof of Lemma~\ref{lem:link}, only \(\ell\) and its descendants, which meet no other disc, can have a gasket meeting \(B_j\).

First claim. \(\cE^c\subset\bigcup_i\Cross_i\), where \(\Cross_i\) is the event that a loop of \(\Gamma\) meets \(B_{k_0\rho}(x_i)\) and \(\C\setminus B_{r_*}(x_i)\). We bound \(\PP[\Cross_1\cap\bigcap_j\mathsf O_{x_j}(\rho,r_*)]\); the other \(i\) are the same. Work in \cite[Setup~5.1]{iso} along a subsequence of a given sequence \(\delta\to0\). Almost surely, for \(n\) large: by Lemma~\ref{lem:arms}(ii), \(\mathsf O_{x_j}(\rho,r_*)\) gives \(F_j:=\mathsf A_{x_j}(4\rho,r_*/2)\cup\mathsf A^*_{x_j}(4\rho,r_*/2)\) at mesh \(\delta_n\); and on \(\Cross_1\), the crossing loop \(L\) has a loop \(\ell\in\cL_n\) with \(\du(\ell,L)<\eps_n\), which meets \(B_{2k_0\rho}(x_1)\) and \(\C\setminus B_{r_*/2}(x_1)\). Let \(\ell'\) be the parent of \(\ell\), the outer loop of the cluster of the other type adjacent to \(\ell\) on its outer side. Then \(\ell\subset\mathcal R(\ell)\cap\mathcal R(\ell')\) in the notation of \cite[Lemma~4.1(b)]{iso}, so the clusters \(C(\ell)\) and \(C(\ell')\), one primal and one dual \cite[Lemma~4.1(a)]{iso}, have vertices within \(3\delta_n\) of every point of \(\ell\). Hence both cross from \(B_{3k_0\rho}(x_1)\) to \(\C\setminus B_{r_*/3}(x_1)\): the event \(\mathsf A^{\rm pd}:=\mathsf A_{x_1}(3k_0\rho,r_*/3)\cap\mathsf A^*_{x_1}(3k_0\rho,r_*/3)\) occurs. By Fatou's lemma,
\[
 \PP\Bigl[\Cross_1\cap\bigcap_j\mathsf O_{x_j}(\rho,r_*)\Bigr]\le\liminf_n\phi^{\delta_n}_{\Sq}\Bigl[\mathsf A^{\rm pd}\cap\bigcap_jF_j\Bigr].
\]
We bound the right side for small \(\delta\), with constants independent of \(\delta\) and \(\rho\). The events at \(x_j\) depend only on the edges of \(\Lambda_{r_*}(x_j)\), and \(|x_i-x_j|_\infty\ge d/\sqrt2>(K_0+1)r_*\); so mixing (Section~\ref{sec:cle-inputs}), applied \(n-1\) times, gives
\[
 \phi^\delta_{\Sq}\Bigl[\mathsf A^{\rm pd}\cap\bigcap_jF_j\Bigr]\le2^n\,\phi^\delta_{\Sq}[\mathsf A^{\rm pd}\cap F_1]\prod_{j\ge2}\phi^\delta_{\Sq}[F_j].
\]
Let \(s_1:=3k_0\rho/(2K_0)\). Then \(F_1\subset F'_1:=\mathsf A_{x_1}(4\rho,s_1)\cup\mathsf A^*_{x_1}(4\rho,s_1)\), which depends only on the edges of \(\Lambda_{s_1+2\delta}(x_1)\), while \(\mathsf A^{\rm pd}\) depends only on the edges with an endpoint outside \(B_{3k_0\rho}(x_1)\), which lie outside \(\Lambda_{K_0(s_1+2\delta)}(x_1)\subset B_{3k_0\rho-2\delta}(x_1)\). So \(\phi^\delta_{\Sq}[\mathsf A^{\rm pd}\cap F_1]\le2\phi^\delta_{\Sq}[F'_1]\,\phi^\delta_{\Sq}[\mathsf A^{\rm pd}]\). By the Harris--FKG inequality for an increasing and a decreasing event and the arm bound for dual paths, \(\phi^\delta_{\Sq}[\mathsf A^{\rm pd}]\le\phi^\delta_{\Sq}[\mathsf A_{x_1}(3k_0\rho,r_*/3)]\cdot C(k_0\rho/r_*)^{c_1}\). By self-duality (Section~\ref{sec:conventions}), \(\phi^\delta_{\Sq}[\mathsf A^*_z(r,s)]=\phi^\delta_{\Sq}[\mathsf A_{z-\delta h}(r,s)]\le\phi^\delta_{\Sq}[\mathsf A_z(r+\delta,s-\delta)]\), so \(\phi^\delta_{\Sq}[F'_1]\le2\phi^\delta_{\Sq}[\mathsf A_{x_1}(4\rho+\delta,s_1-\delta)]\) and \(\phi^\delta_{\Sq}[F_j]\le2\phi^\delta_{\Sq}[\mathsf A_{x_j}(5\rho,r_*/4)]\). Finally, since \(4\rho+\delta<s_1/2\) (as \(k_0\ge10K_0\)), the arms \(\mathsf A_{x_1}(4\rho+\delta,s_1-\delta)\), \(\mathsf A_{x_1}(s_1/2,6k_0\rho)\) and \(\mathsf A_{x_1}(3k_0\rho,r_*/3)\), with open circuits around \(x_1\) in the annuli between radii \(s_1/2\) and \(s_1-\delta\) and between \(3k_0\rho\) and \(6k_0\rho\), together contain an open path from \(B_{4\rho+\delta}(x_1)\) to \(\C\setminus B_{r_*/3}(x_1)\). The middle arm crosses an annulus of ratio \(8K_0\) and the circuits lie in annuli of bounded ratio, so these three events have probability at least \(c(K_0)>0\) \cite[Proposition~3.1 and Corollary~3.2(a)]{iso}, and by FKG
\[
 \phi^\delta_{\Sq}[\mathsf A_{x_1}(4\rho+\delta,s_1-\delta)]\,\phi^\delta_{\Sq}[\mathsf A_{x_1}(3k_0\rho,r_*/3)]\le C(K_0)\,\phi^\delta_{\Sq}[\mathsf A_{x_1}(5\rho,r_*/4)].
\]
Altogether, the right side of the Fatou bound is at most
\[
 C_{n,K_0}(k_0\rho/r_*)^{c_1}\prod_j\limsup_\delta\phi^\delta_{\Sq}[\mathsf A_{x_j}(5\rho,r_*/4)].
\]
By Lemma~\ref{lem:arms}(i), the translation invariance of \(\Gamma\) \cite[Theorem~A.1]{mww} and Lemma~\ref{lem:onearm}, each factor is at most \(\PP[\mathsf O(10\rho,r_*/8)]\le C_\lambda(80\rho/r_*)^\lambda\) for every \(\lambda<1/8\). Choosing \(\lambda\) with \(n(1/8-\lambda)<c_1\), the bound is \(O(\rho^{c_1+n\lambda})=o(\rho^{n/8})\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cle} and of Theorem~\ref{thm:main}(b)}

\begin{proof}[Proof of Theorem~\ref{thm:cle}]
Fix \(k_0\ge10K_0\) and \(r_*\) as in Section~\ref{sec:decomp}, and \(\rho<r_*/k_0\). Write \(X:=\one_\cE\one_\cH\prod_i(\rho/\CR_i)^{1/8}\in[0,1]\), and \(\mathsf O_\cap:=\bigcap_j\mathsf O_{x_j}(\rho,r_*)\).

\emph{In \(D_R\).} By Lemma~\ref{lem:gff}, \(\lim_k\E^{D_R}[P_k]\) exists. By Lemma~\ref{lem:local}(a), bounded convergence, and Lemma~\ref{lem:link} (last claim), \(\sum_{\xi:\,\sum_j\xi_j\in4\Z}\lim_k\E^{D_R}[P_k\one_\cE]=2^{n-1}\E^{D_R}[X]\), using that \(\Theta_i\) does not depend on \(\xi\). By Lemma~\ref{lem:remainder} (second claim) and \(|P_k|\le1\), \(\limsup_k|\E^{D_R}[P_k\one_{\cE^c}]|\le\PP_{D_R}[\cE^c\cap\mathsf O_\cap]\). With Corollary~\ref{cor:discs},
\[
 2^{n-1}\E^{D_R}[X]=\rho^{n/8}\bigl(\Sigma_n(x)+o_R(1)\bigr)+O\bigl(2^n\,\PP_{D_R}[\cE^c\cap\mathsf O_\cap]\bigr).
\]
By Lemma~\ref{lem:local}(b), \(\PP_{D_R}[\cH\cap\mathrm{Arms}\cap\cE]=C_*^n\E^{D_R}[X\prod_i(1+\eta_i)]\), and \(\prod_i(1+\eta_i)\) lies in \([(1-\eta(k_0))^n,(1+\eta(k_0))^n]\).

\emph{In the plane.} Let \(R\to\infty\). By Lemma~\ref{lem:plane}, \(X\), \(\one\{\cH\cap\mathrm{Arms}\cap\cE\}\) and \(\one\{\cE^c\cap\mathsf O_\cap\}\) are bounded functions of \(\Gamma^{(M)}\), so their expectations converge to those under \(\Gamma\). With Lemma~\ref{lem:remainder},
\[
 2^{n-1}\E_\Gamma[X]=\rho^{n/8}\Sigma_n(x)+o(\rho^{n/8}),
\]
and
\[
 \PP_\Gamma[\cH\cap\mathrm{Arms}\cap\cE]=C_*^n\bigl(1+O(\eta(k_0))\bigr)\,2^{1-n}\bigl(\rho^{n/8}\Sigma_n(x)+o(\rho^{n/8})\bigr).
\]
By Lemma~\ref{lem:link} on \(\cE\), and by Lemma~\ref{lem:remainder} off \(\cE\), where \(|\sum_{\Pi,Q}\mu(\Pi,Q)N_\rho(Q;x)|\le C_n\) and the sum vanishes off \(\mathsf O_\cap\),
\begin{align*}
 \sum_{\Pi\text{ even}}\ \sum_{Q\ge\Pi}\mu(\Pi,Q)\,Y_Q(\rho;x)&=\tfrac12\PP_\Gamma[\cH\cap\mathrm{Arms}\cap\cE]+O\bigl(\PP_\Gamma[\cE^c\cap\mathsf O_\cap]\bigr)\\
 &=2^{-n}C_*^n\rho^{n/8}\Sigma_n(x)\bigl(1+O(\eta(k_0))\bigr)+o(\rho^{n/8}).
\end{align*}
The left side does not depend on \(k_0\) or \(r_*\). So the limit superior and the limit inferior of \(\rho^{-n/8}\) times the left side lie in \(2^{-n}C_*^n\Sigma_n(x)[1-C\eta(k_0),1+C\eta(k_0)]\) for every \(k_0\ge10K_0\), and \(k_0\to\infty\) proves the asymptotic. For \(n=2\) and \(x=(0,e_1)\), the only even partition is \(\{[2]\}\), the left side is \(Y(0,e_1;\rho)\), and \(\Sigma_2(0,e_1)=2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b) under \textup{(H1)}, \textup{(H2)} and \textup{(AL)}]
By Theorem~\ref{thm:patterns}(i), for \(G=\Sq\) under (H2) alone (Remark~\ref{rem:hyp-use}), every \(P_C(Q;x)\) exists, so
\[
 F_n(x)=\lim_{\rho\to0}\frac{\sum_{\Pi\text{ even}}\sum_{Q\ge\Pi}\mu(\Pi,Q)\,Y_Q(\rho;x)}{Y(0,e_1;\rho)^{n/2}}=\frac{2^{-n}C_*^n\Sigma_n(x)}{(C_*^2/2)^{n/2}}=2^{-n/2}\Sigma_n(x)
\]
by Theorem~\ref{thm:cle}, which uses (H2) and (AL), and \(0<C_*<\infty\) (Lemma~\ref{lem:Cstar}). By Theorem~\ref{thm:main}(a), which uses (H1) and (H2), \(L_G(x)=F_n(x)\) on every \(G\).
\end{proof}

\section{Scope}\label{sec:scope}

\emph{Quantitative errors.} Each normalized probability \(\phi^\delta[\cC(Q;v)]/\prod_ka_\delta(v_k)\) converges on its own (Proposition~\ref{prop:PC}), and the spin correlations and pattern probabilities are fixed finite combinations of them; so no lower bound on \(\phi^\delta[\cG(\Pi;v)]\) relative to \(\phi^\delta[\cC(\Pi;v)]\) is needed for the limits. Such bounds, as in \cite[Section~5]{mp} on \(\delta\Z^2\), would matter for relative error estimates, which we do not state. We also state no uniformity in \(x\).

\emph{Other settings.} For \(1\le q<4\), Lemma~\ref{lem:factor} holds as stated, but the passage to the limit would need a CLE\(_\kappa\) convergence statement on the square lattice in place of (H2), with an argument excluding doubling \cite[Section~9]{iso}. Bounded domains are not treated, since convergence in domains of \(G\) is not claimed in \cite{hm}. The magnetization field of \cite[Theorem~2.3]{cx} is not considered on \(G\).

\emph{Role of bi-periodicity.} For isoradial graphs that are not bi-periodic, (H1) is not available, and the local factor \(\theta_\delta(v,\rho)\) need not be the same at \(v\) and at the reference point \(v+\delta t_\delta\), so the normalization would not cancel it.

\end{document}